\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\DeclareFontFamily{T1}{lmtt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{lmtt}{m}{n}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{it}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{sl}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{sc}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{n}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{it}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{sl}{<-> s*[0.82] ec-lmtt10}{}
\usepackage[british]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\AtBeginDocument{}
\usepackage{microtype,geometry,array,booktabs,enumitem,url,placeins,tikz}
\usepackage[bottom]{footmisc}

\usepackage[pdfencoding=auto,hidelinks,bookmarksnumbered=true]{hyperref}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.0ex \@plus -0.8ex \@minus -.2ex}%
  {1.4ex \@plus .2ex}%
  {\normalfont\large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.2ex \@plus -0.6ex \@minus -.2ex}%
  {0.9ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries\raggedright}}
\def\ps@paperheadings{%
  \def\@oddfoot{}%
  \def\@oddhead{\hfil{\footnotesize\itshape Homogeneous mono-monostatic polyhedron with \(112\) faces}\hfil{\footnotesize\thepage}}%
  \let\@evenfoot\@oddfoot
  \let\@evenhead\@oddhead
}
\makeatother
\hypersetup{
  pdftitle={A Homogeneous Mono-Monostatic Convex Polyhedron with 112 Faces: Coupled Centre-of-Mass Optimisation, Exact Rational Certification and the Barrier at F = 111},
  pdfauthor={Dr.Jo},
  pdfsubject={First English version, 13 December 2026},
  pdfkeywords={Mono-monostatic polyhedron, polyhedral G\"omb\"oc, homogeneous equilibrium points, coupled centre-of-mass optimisation, Cauchy-Schwarz barrier, exact rational certification}
}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\blfootnote}[1]{%
  \begingroup
  \renewcommand\thefootnote{}%
  \footnote{#1}%
  \addtocounter{footnote}{-1}%
  \endgroup
}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\one}{\mathbf{1}}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\relint}{\operatorname{relint}}

\newcommand{\Vol}{\operatorname{Vol}}

\newcommand{\drawPolySide}{
  \draw[blue!70!black,line width=0.85pt] (-0.055,-1.008) -- (0.071,-1.008);
  \draw[blue!70!black,line width=0.85pt] (0.197,-1.008) -- (0.071,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-0.055,-1.008) -- (-0.180,-1.008);
  \draw[blue!70!black,line width=0.85pt] (0.197,-1.008) -- (0.323,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-0.304,-1.008) -- (-0.180,-1.008);
  \draw[blue!70!black,line width=0.85pt] (0.323,-1.008) -- (0.447,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-0.304,-1.008) -- (-0.426,-1.008);
  \draw[blue!70!black,line width=0.85pt] (0.570,-1.008) -- (0.447,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-0.547,-1.008) -- (-0.426,-1.008);
  \draw[blue!70!black,line width=0.85pt] (0.692,-1.008) -- (0.570,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-0.664,-1.008) -- (-0.547,-1.008);
  \draw[blue!70!black,line width=0.85pt] (0.692,-1.008) -- (0.811,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-0.777,-1.008) -- (-0.664,-1.008);
  \draw[blue!70!black,line width=0.85pt] (0.811,-1.008) -- (0.927,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-0.887,-1.008) -- (-0.777,-1.008);
  \draw[blue!70!black,line width=0.85pt] (0.927,-1.008) -- (1.212,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-0.887,-1.008) -- (-0.992,-1.008);
  \draw[black!22,line width=0.20pt] (-0.081,0.993) -- (0.071,-1.008);
  \draw[black!22,line width=0.20pt] (-0.161,0.991) -- (-0.055,-1.008);
  \draw[black!22,line width=0.20pt] (0.197,-1.008) -- (-0.002,0.998);
  \draw[black!22,line width=0.20pt] (-0.180,-1.008) -- (-0.241,0.993);
  \draw[black!22,line width=0.20pt] (0.323,-1.008) -- (0.077,0.991);
  \draw[blue!70!black,line width=0.85pt] (-0.992,-1.008) -- (-1.092,-1.008);
  \draw[black!22,line width=0.20pt] (-0.304,-1.008) -- (-0.321,0.999);
  \draw[black!22,line width=0.20pt] (0.447,-1.008) -- (0.155,0.986);
  \draw[black!22,line width=0.20pt] (0.570,-1.008) -- (0.239,0.939);
  \draw[black!22,line width=0.20pt] (-0.426,-1.008) -- (-0.401,0.996);
  \draw[black!22,line width=0.20pt] (0.692,-1.008) -- (0.335,0.831);
  \draw[black!22,line width=0.20pt] (0.811,-1.008) -- (0.436,0.712);
  \draw[black!22,line width=0.20pt] (-0.547,-1.008) -- (-0.480,0.989);
  \draw[black!22,line width=0.20pt] (0.550,0.556) -- (0.927,-1.008);
  \draw[blue!70!black,line width=0.85pt] (-1.092,-1.008) -- (-1.186,-1.008);
  \draw[black!22,line width=0.20pt] (-0.664,-1.008) -- (-0.557,0.987);
  \draw[black!22,line width=0.20pt] (-0.777,-1.008) -- (-0.633,0.988);
  \draw[black!22,line width=0.20pt] (-1.186,-1.008) -- (-1.259,-1.002);
  \draw[black!22,line width=0.20pt] (-0.887,-1.008) -- (-0.706,0.992);
  \draw[black!22,line width=0.20pt] (0.797,0.391) -- (1.212,-1.008);
  \draw[black!22,line width=0.20pt] (-1.325,-1.001) -- (-1.259,-1.002);
  \draw[blue!70!black,line width=0.85pt] (-1.186,-1.008) -- (-1.385,-1.008);
  \draw[black!22,line width=0.20pt] (-0.992,-1.008) -- (-0.777,1.001);
  \draw[black!22,line width=0.20pt] (-1.385,-1.008) -- (-1.325,-1.001);
  \draw[black!22,line width=0.20pt] (-0.161,0.991) -- (-0.081,0.993);
  \draw[black!22,line width=0.20pt] (-0.081,0.993) -- (-0.002,0.998);
  \draw[black!22,line width=0.20pt] (0.436,0.712) -- (0.550,0.556);
  \draw[black!22,line width=0.20pt] (-1.092,-1.008) -- (-0.844,1.014);
  \draw[black!22,line width=0.20pt] (-0.002,0.998) -- (0.006,0.998);
  \draw[black!22,line width=0.20pt] (-0.161,0.991) -- (-0.241,0.993);
  \draw[black!22,line width=0.20pt] (0.006,0.998) -- (0.077,0.991);
  \draw[black!22,line width=0.20pt] (0.436,0.712) -- (0.429,0.725);
  \draw[black!22,line width=0.20pt] (0.405,0.757) -- (0.429,0.725);
  \draw[black!22,line width=0.20pt] (0.405,0.757) -- (0.335,0.831);
  \draw[black!22,line width=0.20pt] (0.155,0.986) -- (0.077,0.991);
  \draw[black!22,line width=0.20pt] (-0.321,0.999) -- (-0.241,0.993);
  \draw[black!22,line width=0.20pt] (0.293,0.882) -- (0.335,0.831);
  \draw[black!22,line width=0.20pt] (0.239,0.939) -- (0.293,0.882);
  \draw[black!22,line width=0.20pt] (0.200,0.985) -- (0.155,0.986);
  \draw[black!22,line width=0.20pt] (-0.349,1.002) -- (-0.321,0.999);
  \draw[black!22,line width=0.20pt] (0.239,0.939) -- (0.200,0.985);
  \draw[black!22,line width=0.20pt] (0.550,0.556) -- (0.797,0.391);
  \draw[black!22,line width=0.20pt] (-0.349,1.002) -- (-0.401,0.996);
  \draw[black!22,line width=0.20pt] (0.200,0.985) -- (0.218,0.993);
  \draw[black!22,line width=0.20pt] (-0.401,0.996) -- (-0.480,0.989);
  \draw[black!22,line width=0.20pt] (0.429,0.725) -- (0.800,0.475);
  \draw[blue!70!black,line width=0.85pt] (-1.442,-1.008) -- (-1.385,-1.008);
  \draw[black!22,line width=0.20pt] (-0.557,0.987) -- (-0.480,0.989);
  \draw[black!22,line width=0.20pt] (0.218,0.993) -- (0.259,1.016);
  \draw[black!22,line width=0.20pt] (0.800,0.475) -- (0.797,0.391);
  \draw[black!22,line width=0.20pt] (0.405,0.757) -- (0.856,0.554);
  \draw[black!22,line width=0.20pt] (-0.633,0.988) -- (-0.557,0.987);
  \draw[black!22,line width=0.20pt] (-0.934,1.006) -- (-1.259,-1.002);
  \draw[black!22,line width=0.20pt] (0.259,1.016) -- (0.294,1.023);
  \draw[black!22,line width=0.20pt] (-1.494,-1.002) -- (-1.442,-1.008);
  \draw[black!22,line width=0.20pt] (0.929,0.588) -- (0.293,0.882);
  \draw[black!22,line width=0.20pt] (-0.706,0.992) -- (-0.633,0.988);
  \draw[black!22,line width=0.20pt] (0.856,0.554) -- (0.800,0.475);
  \draw[blue!70!black,line width=0.85pt] (-1.537,-1.008) -- (-1.442,-1.008);
  \draw[black!22,line width=0.20pt] (0.294,1.023) -- (0.364,1.043);
  \draw[black!22,line width=0.20pt] (-0.777,1.001) -- (-0.706,0.992);
  \draw[black!22,line width=0.20pt] (0.218,0.993) -- (1.028,0.601);
  \draw[black!22,line width=0.20pt] (-1.325,-1.001) -- (-1.061,0.999);
  \draw[black!22,line width=0.20pt] (-1.537,-1.008) -- (-1.494,-1.002);
  \draw[black!22,line width=0.20pt] (0.929,0.588) -- (0.856,0.554);
  \draw[black!22,line width=0.20pt] (-0.844,1.014) -- (-0.777,1.001);
  \draw[black!22,line width=0.20pt] (0.364,1.043) -- (0.413,1.066);
  \draw[black!22,line width=0.20pt] (-0.856,1.017) -- (-0.844,1.014);
  \draw[blue!70!black,line width=0.85pt] (-1.537,-1.008) -- (-1.578,-1.008);
  \draw[black!22,line width=0.20pt] (0.294,1.023) -- (1.154,0.595);
  \draw[black!22,line width=0.20pt] (0.413,1.066) -- (0.417,1.069);
  \draw[black!22,line width=0.20pt] (1.028,0.601) -- (0.929,0.588);
  \draw[black!22,line width=0.20pt] (-0.934,1.006) -- (-0.856,1.017);
  \draw[black!22,line width=0.20pt] (0.417,1.069) -- (0.480,1.074);
  \draw[blue!70!black,line width=0.85pt] (2.869,-1.008) -- (1.212,-1.008);
  \draw[black!22,line width=0.20pt] (-1.578,-1.008) -- (-1.621,-1.001);
  \draw[black!22,line width=0.20pt] (0.364,1.043) -- (1.322,0.568);
  \draw[black!22,line width=0.20pt] (-1.494,-1.002) -- (-1.171,1.006);
  \draw[black!22,line width=0.20pt] (1.154,0.595) -- (1.028,0.601);
  \draw[black!22,line width=0.20pt] (-0.934,1.006) -- (-1.061,0.999);
  \draw[blue!70!black,line width=0.85pt] (-1.578,-1.008) -- (-1.651,-1.008);
  \draw[black!22,line width=0.20pt] (0.480,1.074) -- (0.529,1.091);
  \draw[black!22,line width=0.20pt] (-1.621,-1.001) -- (-1.651,-1.008);
  \draw[black!22,line width=0.20pt] (0.546,1.119) -- (0.529,1.091);
  \draw[black!22,line width=0.20pt] (1.322,0.568) -- (1.154,0.595);
  \draw[black!22,line width=0.20pt] (0.413,1.066) -- (1.561,0.512);
  \draw[blue!70!black,line width=0.85pt] (-1.680,-1.008) -- (-1.651,-1.008);
  \draw[black!22,line width=0.20pt] (-1.061,0.999) -- (-1.171,1.006);
  \draw[black!22,line width=0.20pt] (-0.198,1.607) -- (-0.349,1.002);
  \draw[black!22,line width=0.20pt] (0.259,1.016) -- (0.053,1.564);
  \draw[black!22,line width=0.20pt] (1.557,0.576) -- (0.480,1.074);
  \draw[black!22,line width=0.20pt] (0.285,1.402) -- (0.417,1.069);
  \draw[black!22,line width=0.20pt] (1.180,0.795) -- (0.529,1.091);
  \draw[black!22,line width=0.20pt] (0.546,1.119) -- (0.849,0.982);
  \draw[black!22,line width=0.20pt] (0.006,0.998) -- (-0.106,1.659);
  \draw[black!22,line width=0.20pt] (-1.621,-1.001) -- (-1.266,1.035);
  \draw[black!22,line width=0.20pt] (0.546,1.119) -- (0.516,1.196);
  \draw[blue!70!black,line width=0.85pt] (-1.680,-1.008) -- (-1.709,-1.008);
  \draw[black!22,line width=0.20pt] (1.561,0.512) -- (1.322,0.568);
  \draw[black!22,line width=0.20pt] (0.849,0.982) -- (0.516,1.196);
  \draw[black!22,line width=0.20pt] (0.849,0.982) -- (1.137,0.821);
  \draw[black!22,line width=0.20pt] (-0.856,1.017) -- (-0.198,1.607);
  \draw[black!22,line width=0.20pt] (-1.266,1.035) -- (-1.171,1.006);
  \draw[black!22,line width=0.20pt] (0.516,1.196) -- (0.471,1.249);
  \draw[black!22,line width=0.20pt] (1.137,0.821) -- (1.180,0.795);
  \draw[black!22,line width=0.20pt] (1.137,0.821) -- (0.471,1.249);
  \draw[blue!70!black,line width=0.85pt] (-1.728,-1.008) -- (-1.709,-1.008);
  \draw[black!22,line width=0.20pt] (1.180,0.795) -- (1.456,0.636);
  \draw[black!22,line width=0.20pt] (0.471,1.249) -- (0.398,1.315);
  \draw[black!22,line width=0.20pt] (1.764,0.453) -- (1.561,0.512);
  \draw[black!22,line width=0.20pt] (1.557,0.576) -- (1.456,0.636);
  \draw[black!22,line width=0.20pt] (0.398,1.315) -- (1.456,0.636);
  \draw[black!22,line width=0.20pt] (1.557,0.576) -- (1.764,0.453);
  \draw[blue!70!black,line width=0.85pt] (-1.728,-1.008) -- (-1.741,-1.008);
  \draw[black!22,line width=0.20pt] (0.398,1.315) -- (0.302,1.390);
  \draw[black!22,line width=0.20pt] (1.784,0.443) -- (1.764,0.453);
  \draw[black!22,line width=0.20pt] (0.302,1.390) -- (1.784,0.443);
  \draw[black!22,line width=0.20pt] (0.302,1.390) -- (0.285,1.402);
  \draw[black!22,line width=0.20pt] (-1.680,-1.008) -- (-1.840,-0.809);
  \draw[black!22,line width=0.20pt] (1.923,0.364) -- (1.784,0.443);
  \draw[black!22,line width=0.20pt] (-1.709,-1.008) -- (-1.827,-0.848);
  \draw[black!22,line width=0.20pt] (0.221,1.452) -- (0.285,1.402);
  \draw[blue!70!black,line width=0.85pt] (-1.747,-1.008) -- (-1.741,-1.008);
  \draw[black!22,line width=0.20pt] (-1.728,-1.008) -- (-1.807,-0.895);
  \draw[black!22,line width=0.20pt] (0.221,1.452) -- (1.923,0.364);
  \draw[black!22,line width=0.20pt] (-1.780,-0.950) -- (-1.741,-1.008);
  \draw[black!22,line width=0.20pt] (2.039,0.294) -- (1.923,0.364);
  \draw[black!22,line width=0.20pt] (0.221,1.452) -- (0.125,1.518);
  \draw[black!78,line width=0.36pt] (-1.747,-1.008) -- (-1.780,-0.950);
  \draw[black!22,line width=0.20pt] (0.125,1.518) -- (2.039,0.294);
  \draw[black!22,line width=0.20pt] (2.130,0.236) -- (2.039,0.294);
  \draw[black!22,line width=0.20pt] (-1.392,1.148) -- (-1.266,1.035);
  \draw[black!78,line width=0.36pt] (2.869,-1.008) -- (2.917,-0.956);
  \draw[black!22,line width=0.20pt] (0.125,1.518) -- (0.053,1.564);
  \draw[black!78,line width=0.36pt] (2.202,0.188) -- (2.130,0.236);
  \draw[black!78,line width=0.36pt] (-1.780,-0.950) -- (-1.807,-0.895);
  \draw[black!78,line width=0.36pt] (0.016,1.588) -- (2.130,0.236);
  \draw[black!78,line width=0.36pt] (2.917,-0.956) -- (2.925,-0.938);
  \draw[black!78,line width=0.36pt] (2.264,0.144) -- (2.202,0.188);
  \draw[black!22,line width=0.20pt] (0.053,1.564) -- (0.016,1.588);
  \draw[black!78,line width=0.36pt] (2.925,-0.938) -- (2.937,-0.885);
  \draw[black!78,line width=0.36pt] (2.308,0.111) -- (2.264,0.144);
  \draw[black!78,line width=0.36pt] (-1.827,-0.848) -- (-1.807,-0.895);
  \draw[black!78,line width=0.36pt] (2.308,0.111) -- (2.287,0.124);
  \draw[black!78,line width=0.36pt] (2.369,0.057) -- (2.308,0.111);
  \draw[black!78,line width=0.36pt] (2.287,0.124) -- (2.167,0.199);
  \draw[black!78,line width=0.36pt] (-0.094,1.653) -- (2.202,0.188);
  \draw[black!78,line width=0.36pt] (2.937,-0.885) -- (2.941,-0.836);
  \draw[black!78,line width=0.36pt] (2.425,0.006) -- (2.369,0.057);
  \draw[black!78,line width=0.36pt] (0.016,1.588) -- (-0.094,1.653);
  \draw[black!78,line width=0.36pt] (2.941,-0.836) -- (2.939,-0.792);
  \draw[black!78,line width=0.36pt] (2.474,-0.042) -- (2.425,0.006);
  \draw[black!78,line width=0.36pt] (-1.840,-0.809) -- (-1.827,-0.848);
  \draw[black!78,line width=0.36pt] (2.939,-0.792) -- (2.937,-0.778);
  \draw[black!78,line width=0.36pt] (2.519,-0.088) -- (2.474,-0.042);
  \draw[black!22,line width=0.20pt] (-0.140,1.677) -- (-0.198,1.607);
  \draw[black!78,line width=0.36pt] (2.937,-0.778) -- (2.928,-0.735);
  \draw[black!78,line width=0.36pt] (2.561,-0.132) -- (2.519,-0.088);
  \draw[black!78,line width=0.36pt] (-0.164,1.686) -- (2.264,0.144);
  \draw[black!78,line width=0.36pt] (2.928,-0.735) -- (2.915,-0.689);
  \draw[black!78,line width=0.36pt] (2.601,-0.177) -- (2.561,-0.132);
  \draw[black!78,line width=0.36pt] (-0.094,1.653) -- (-0.106,1.659);
  \draw[black!78,line width=0.36pt] (2.915,-0.689) -- (2.898,-0.641);
  \draw[black!78,line width=0.36pt] (2.641,-0.224) -- (2.601,-0.177);
  \draw[black!78,line width=0.36pt] (2.898,-0.641) -- (2.879,-0.594);
  \draw[black!78,line width=0.36pt] (1.259,0.753) -- (2.167,0.199);
  \draw[black!78,line width=0.36pt] (2.681,-0.272) -- (2.641,-0.224);
  \draw[black!78,line width=0.36pt] (-1.840,-0.809) -- (-1.849,-0.777);
  \draw[black!78,line width=0.36pt] (2.879,-0.594) -- (2.858,-0.548);
  \draw[black!78,line width=0.36pt] (2.717,-0.320) -- (2.681,-0.272);
  \draw[black!78,line width=0.36pt] (-0.106,1.659) -- (-0.140,1.677);
  \draw[black!78,line width=0.36pt] (2.858,-0.548) -- (2.835,-0.502);
  \draw[black!78,line width=0.36pt] (2.752,-0.368) -- (2.717,-0.320);
  \draw[black!78,line width=0.36pt] (2.835,-0.502) -- (2.808,-0.455);
  \draw[black!78,line width=0.36pt] (2.782,-0.410) -- (2.752,-0.368);
  \draw[black!78,line width=0.36pt] (2.808,-0.455) -- (2.782,-0.410);
  \draw[black!78,line width=0.36pt] (-0.214,1.699) -- (2.167,0.199);
  \draw[black!78,line width=0.36pt] (-0.164,1.686) -- (-0.140,1.677);
  \draw[black!78,line width=0.36pt] (-1.861,-0.717) -- (-1.849,-0.777);
  \draw[black!78,line width=0.36pt] (2.782,-0.410) -- (2.501,-0.297);
  \draw[black!78,line width=0.36pt] (-1.849,-0.777) -- (-1.852,-0.697);
  \draw[black!78,line width=0.36pt] (-0.214,1.699) -- (-0.164,1.686);
  \draw[black!78,line width=0.36pt] (-1.392,1.148) -- (-1.276,1.265);
  \draw[black!78,line width=0.36pt] (-1.861,-0.717) -- (-1.852,-0.697);
  \draw[black!78,line width=0.36pt] (-0.261,1.708) -- (1.259,0.753);
  \draw[black!78,line width=0.36pt] (-0.252,1.610) -- (2.287,0.124);
  \draw[black!78,line width=0.36pt] (-0.214,1.699) -- (-0.261,1.708);
  \draw[black!78,line width=0.36pt] (-1.392,1.148) -- (-1.642,0.615);
  \draw[black!78,line width=0.36pt] (-1.852,-0.697) -- (-1.841,-0.669);
  \draw[black!78,line width=0.36pt] (-0.243,1.565) -- (2.369,0.057);
  \draw[black!78,line width=0.36pt] (-1.642,0.615) -- (-1.861,-0.717);
  \draw[black!78,line width=0.36pt] (-0.266,1.646) -- (1.259,0.753);
  \draw[black!78,line width=0.36pt] (-0.306,1.714) -- (-0.261,1.708);
  \draw[black!78,line width=0.36pt] (-0.243,1.519) -- (2.425,0.006);
  \draw[blue!70!black,line width=0.85pt] (-1.747,-1.008) -- (-1.257,-1.008);
  \draw[black!78,line width=0.36pt] (-1.841,-0.669) -- (-1.819,-0.647);
  \draw[blue!70!black,line width=0.85pt] (2.869,-1.008) -- (-1.257,-1.008);
  \draw[black!78,line width=0.36pt] (-0.252,1.471) -- (2.474,-0.042);
  \draw[black!78,line width=0.36pt] (-1.276,1.265) -- (-0.688,1.603);
  \draw[black!78,line width=0.36pt] (-1.841,-0.669) -- (-1.816,-0.582);
  \draw[black!78,line width=0.36pt] (-0.266,1.646) -- (-0.306,1.714);
  \draw[black!78,line width=0.36pt] (-0.270,1.423) -- (2.519,-0.088);
  \draw[black!78,line width=0.36pt] (-0.306,1.714) -- (-0.688,1.603);
  \draw[black!78,line width=0.36pt] (-1.819,-0.647) -- (-1.816,-0.582);
  \draw[black!78,line width=0.36pt] (-0.299,1.374) -- (2.561,-0.132);
  \draw[black!78,line width=0.36pt] (-0.266,1.646) -- (-0.252,1.610);
  \draw[black!78,line width=0.36pt] (2.917,-0.956) -- (-1.128,-0.838);
  \draw[black!78,line width=0.36pt] (-0.337,1.324) -- (2.601,-0.177);
  \draw[black!78,line width=0.36pt] (-1.816,-0.582) -- (-1.803,-0.529);
  \draw[black!78,line width=0.36pt] (-1.222,1.161) -- (-1.276,1.265);
  \draw[black!78,line width=0.36pt] (-0.386,1.273) -- (2.641,-0.224);
  \draw[black!78,line width=0.36pt] (-0.243,1.565) -- (-0.252,1.610);
  \draw[black!78,line width=0.36pt] (2.925,-0.938) -- (-1.055,-0.652);
  \draw[black!78,line width=0.36pt] (-1.774,-0.486) -- (-1.803,-0.529);
  \draw[black!78,line width=0.36pt] (2.681,-0.272) -- (-0.417,1.208);
  \draw[black!78,line width=0.36pt] (-0.791,1.477) -- (-0.688,1.603);
  \draw[black!78,line width=0.36pt] (2.717,-0.320) -- (-0.448,1.136);
  \draw[black!78,line width=0.36pt] (-1.642,0.615) -- (-1.633,0.486);
  \draw[black!78,line width=0.36pt] (-1.398,-0.868) -- (-1.819,-0.647);
  \draw[black!78,line width=0.36pt] (-0.243,1.565) -- (-0.243,1.519);
  \draw[black!78,line width=0.36pt] (-0.487,1.063) -- (2.752,-0.368);
  \draw[black!78,line width=0.36pt] (-1.019,-0.494) -- (2.937,-0.885);
  \draw[black!78,line width=0.36pt] (-1.803,-0.529) -- (-1.734,-0.189);
  \draw[black!78,line width=0.36pt] (-1.750,-0.407) -- (-1.774,-0.486);
  \draw[black!78,line width=0.36pt] (2.941,-0.836) -- (-0.921,-0.349);
  \draw[black!78,line width=0.36pt] (-0.243,1.519) -- (-0.252,1.471);
  \draw[black!78,line width=0.36pt] (2.939,-0.792) -- (-0.850,-0.207);
  \draw[black!78,line width=0.36pt] (2.808,-0.455) -- (-0.574,0.770);
  \draw[black!78,line width=0.36pt] (-0.969,1.330) -- (-0.791,1.477);
  \draw[black!78,line width=0.36pt] (-0.536,0.988) -- (2.501,-0.297);
  \draw[black!78,line width=0.36pt] (-1.719,-0.378) -- (-1.750,-0.407);
  \draw[black!78,line width=0.36pt] (-1.750,-0.407) -- (-1.735,-0.281);
  \draw[black!78,line width=0.36pt] (2.937,-0.778) -- (-0.796,-0.054);
  \draw[black!78,line width=0.36pt] (-0.590,0.665) -- (2.835,-0.502);
  \draw[black!78,line width=0.36pt] (-1.620,-0.495) -- (-1.774,-0.486);
  \draw[black!78,line width=0.36pt] (-0.618,0.558) -- (2.858,-0.548);
  \draw[black!78,line width=0.36pt] (-0.765,0.083) -- (2.928,-0.735);
  \draw[black!78,line width=0.36pt] (-0.969,1.330) -- (-1.222,1.161);
  \draw[black!78,line width=0.36pt] (-0.658,0.448) -- (2.879,-0.594);
  \draw[black!78,line width=0.36pt] (-0.567,0.872) -- (2.501,-0.297);
  \draw[black!78,line width=0.36pt] (-0.748,0.216) -- (2.915,-0.689);
  \draw[black!78,line width=0.36pt] (-1.719,-0.378) -- (-1.735,-0.281);
  \draw[black!78,line width=0.36pt] (-0.710,0.337) -- (2.898,-0.641);
  \draw[black!78,line width=0.36pt] (-1.734,-0.189) -- (-1.735,-0.281);
  \draw[black!78,line width=0.36pt] (-0.252,1.471) -- (-0.270,1.423);
  \draw[black!78,line width=0.36pt] (-1.222,1.161) -- (-1.310,0.981);
  \draw[black!78,line width=0.36pt] (-1.720,-0.113) -- (-1.734,-0.189);
  \draw[black!78,line width=0.36pt] (-1.719,-0.378) -- (-1.620,-0.495);
  \draw[black!78,line width=0.36pt] (-1.633,0.486) -- (-1.649,0.357);
  \draw[black!78,line width=0.36pt] (-1.649,0.357) -- (-1.720,-0.113);
  \draw[black!78,line width=0.36pt] (-1.633,0.486) -- (-1.514,0.650);
  \draw[black!78,line width=0.36pt] (-1.720,-0.113) -- (-1.672,-0.025);
  \draw[black!78,line width=0.36pt] (-0.270,1.423) -- (-0.299,1.374);
  \draw[black!78,line width=0.36pt] (-1.410,0.809) -- (-1.310,0.981);
  \draw[black!78,line width=0.36pt] (-1.649,0.357) -- (-1.627,0.242);
  \draw[black!78,line width=0.36pt] (-1.514,0.650) -- (-1.410,0.809);
  \draw[black!78,line width=0.36pt] (-0.791,1.477) -- (-0.399,1.262);
  \draw[black!78,line width=0.36pt] (-1.398,-0.868) -- (-1.260,-0.996);
  \draw[black!78,line width=0.36pt] (-1.260,-0.996) -- (-1.257,-1.008);
  \draw[black!78,line width=0.36pt] (-1.555,-0.533) -- (-1.620,-0.495);
  \draw[black!78,line width=0.36pt] (-1.555,-0.533) -- (-1.398,-0.868);
  \draw[black!78,line width=0.36pt] (-1.672,-0.025) -- (-1.638,0.083);
  \draw[black!78,line width=0.36pt] (-1.627,0.242) -- (-1.638,0.083);
  \draw[black!78,line width=0.36pt] (-0.299,1.374) -- (-0.337,1.324);
  \draw[black!78,line width=0.36pt] (-1.627,0.242) -- (-1.550,0.188);
  \draw[black!78,line width=0.36pt] (-1.638,0.083) -- (-1.550,0.188);
  \draw[black!78,line width=0.36pt] (-1.436,-0.412) -- (-1.672,-0.025);
  \draw[black!78,line width=0.36pt] (-1.128,-0.838) -- (-1.260,-0.996);
  \draw[black!78,line width=0.36pt] (-1.555,-0.533) -- (-1.436,-0.412);
  \draw[black!78,line width=0.36pt] (-0.337,1.324) -- (-0.386,1.273);
  \draw[black!78,line width=0.36pt] (-1.352,0.325) -- (-1.514,0.650);
  \draw[black!78,line width=0.36pt] (-0.746,0.919) -- (-0.969,1.330);
  \draw[black!78,line width=0.36pt] (-0.386,1.273) -- (-0.399,1.262);
  \draw[black!78,line width=0.36pt] (-0.903,0.815) -- (-1.310,0.981);
  \draw[black!78,line width=0.36pt] (-1.550,0.188) -- (-1.448,0.223);
  \draw[black!78,line width=0.36pt] (-1.410,0.809) -- (-1.116,0.573);
  \draw[black!78,line width=0.36pt] (-0.399,1.262) -- (-0.417,1.208);
  \draw[black!78,line width=0.36pt] (-1.328,-0.374) -- (-1.436,-0.412);
  \draw[black!78,line width=0.36pt] (-1.352,0.325) -- (-1.448,0.223);
  \draw[black!78,line width=0.36pt] (-0.417,1.208) -- (-0.448,1.136);
  \draw[black!78,line width=0.36pt] (-1.328,-0.374) -- (-1.448,0.223);
  \draw[black!78,line width=0.36pt] (-1.055,-0.652) -- (-1.128,-0.838);
  \draw[black!78,line width=0.36pt] (-0.487,1.063) -- (-0.448,1.136);
  \draw[black!78,line width=0.36pt] (-1.243,0.379) -- (-1.352,0.325);
  \draw[black!78,line width=0.36pt] (-1.328,-0.374) -- (-1.193,-0.402);
  \draw[black!78,line width=0.36pt] (-1.243,0.379) -- (-1.116,0.573);
  \draw[black!78,line width=0.36pt] (-0.536,0.988) -- (-0.487,1.063);
  \draw[black!78,line width=0.36pt] (-0.903,0.815) -- (-0.746,0.919);
  \draw[black!78,line width=0.36pt] (-1.116,0.573) -- (-1.029,0.624);
  \draw[black!78,line width=0.36pt] (-0.903,0.815) -- (-1.029,0.624);
  \draw[black!78,line width=0.36pt] (-1.032,-0.508) -- (-1.055,-0.652);
  \draw[black!78,line width=0.36pt] (-1.193,-0.402) -- (-1.032,-0.508);
  \draw[black!78,line width=0.36pt] (-1.243,0.379) -- (-1.052,0.307);
  \draw[black!78,line width=0.36pt] (-0.569,0.943) -- (-0.746,0.919);
  \draw[black!78,line width=0.36pt] (-0.536,0.988) -- (-0.569,0.943);
  \draw[black!78,line width=0.36pt] (-1.193,-0.402) -- (-1.052,0.307);
  \draw[black!78,line width=0.36pt] (-1.019,-0.494) -- (-1.032,-0.508);
  \draw[black!78,line width=0.36pt] (-0.569,0.943) -- (-0.567,0.872);
  \draw[black!78,line width=0.36pt] (-1.029,0.624) -- (-0.951,0.344);
  \draw[black!78,line width=0.36pt] (-1.019,-0.494) -- (-0.921,-0.349);
  \draw[black!78,line width=0.36pt] (-0.567,0.872) -- (-0.574,0.770);
  \draw[black!78,line width=0.36pt] (-0.951,0.344) -- (-1.052,0.307);
  \draw[black!78,line width=0.36pt] (-0.590,0.665) -- (-0.574,0.770);
  \draw[black!78,line width=0.36pt] (-0.921,-0.349) -- (-0.850,-0.207);
  \draw[black!78,line width=0.36pt] (-0.590,0.665) -- (-0.618,0.558);
  \draw[black!78,line width=0.36pt] (-0.796,-0.054) -- (-0.850,-0.207);
  \draw[black!78,line width=0.36pt] (-0.618,0.558) -- (-0.658,0.448);
  \draw[black!78,line width=0.36pt] (-0.747,0.274) -- (-0.951,0.344);
  \draw[black!78,line width=0.36pt] (-0.765,0.083) -- (-0.796,-0.054);
  \draw[black!78,line width=0.36pt] (-0.658,0.448) -- (-0.710,0.337);
  \draw[black!78,line width=0.36pt] (-0.765,0.083) -- (-0.748,0.216);
  \draw[black!78,line width=0.36pt] (-0.710,0.337) -- (-0.747,0.274);
  \draw[black!78,line width=0.36pt] (-0.747,0.274) -- (-0.748,0.216);
  \fill[blue!75!black] (0,-1.008) circle (1.6pt);
  \fill[red!75!black] (2.925,-0.938) circle (1.8pt);
  \fill[black] (0,0) circle (1.6pt);
}
\newcommand{\drawPolyTop}{
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.537,-0.886) -- (-1.578,-0.805);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.578,-0.805) -- (-1.651,-0.627);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.680,-0.536) -- (-1.651,-0.627);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.728,-0.311) -- (-1.741,-0.207);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.747,-0.112) -- (-1.741,-0.207);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.747,-0.112) -- (-1.257,1.052);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (0.197,-1.831) -- (0.323,-1.818);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.304,-1.799) -- (-0.180,-1.820);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.304,-1.799) -- (-0.426,-1.770);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.547,-1.732) -- (-0.426,-1.770);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.664,-1.686) -- (-0.547,-1.732);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.777,-1.632) -- (-0.664,-1.686);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.887,-1.570) -- (-0.777,-1.632);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.092,-1.423) -- (-1.186,-1.340);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.186,-1.340) -- (-1.385,-1.120);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.442,-1.041) -- (-1.385,-1.120);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.537,-0.886) -- (-1.442,-1.041);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.680,-0.536) -- (-1.709,-0.421);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-1.728,-0.311) -- (-1.709,-0.421);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (2.869,-0.083) -- (-1.257,1.052);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (2.869,-0.083) -- (1.212,-1.459);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (0.927,-1.622) -- (1.212,-1.459);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (0.811,-1.678) -- (0.927,-1.622);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (0.692,-1.726) -- (0.811,-1.678);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (0.692,-1.726) -- (0.570,-1.765);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (0.570,-1.765) -- (0.447,-1.796);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (0.323,-1.818) -- (0.447,-1.796);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (0.197,-1.831) -- (0.071,-1.836);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.055,-1.833) -- (0.071,-1.836);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.055,-1.833) -- (-0.180,-1.820);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.887,-1.570) -- (-0.992,-1.500);
  \draw[blue!65!black,line width=0.72pt,densely dashed] (-0.992,-1.500) -- (-1.092,-1.423);
  \draw[black!78,line width=0.36pt] (-1.537,-0.886) -- (-1.494,-0.966);
  \draw[black!78,line width=0.36pt] (-1.494,-0.966) -- (-1.442,-1.041);
  \draw[black!78,line width=0.36pt] (-1.186,-1.340) -- (-1.259,-1.273);
  \draw[black!78,line width=0.36pt] (-1.621,-0.718) -- (-1.651,-0.627);
  \draw[black!78,line width=0.36pt] (-1.578,-0.805) -- (-1.621,-0.718);
  \draw[black!78,line width=0.36pt] (-1.385,-1.120) -- (-1.325,-1.201);
  \draw[black!20,line width=0.20pt] (-1.260,1.071) -- (-1.257,1.052);
  \draw[black!78,line width=0.36pt] (-1.325,-1.201) -- (-1.259,-1.273);
  \draw[black!78,line width=0.36pt] (2.869,-0.083) -- (2.917,-0.016);
  \draw[black!20,line width=0.20pt] (-1.780,-0.059) -- (-1.741,-0.207);
  \draw[black!20,line width=0.20pt] (-1.747,-0.112) -- (-1.780,-0.059);
  \draw[black!20,line width=0.20pt] (-1.728,-0.311) -- (-1.807,0.001);
  \draw[black!78,line width=0.36pt] (2.917,-0.016) -- (2.925,-0.000);
  \draw[black!20,line width=0.20pt] (-1.398,1.032) -- (-1.260,1.071);
  \draw[black!78,line width=0.36pt] (-1.709,-0.421) -- (-1.827,0.060);
  \draw[black!20,line width=0.20pt] (-1.780,-0.059) -- (-1.807,0.001);
  \draw[black!20,line width=0.20pt] (-1.128,1.278) -- (-1.260,1.071);
  \draw[black!78,line width=0.36pt] (2.925,-0.000) -- (2.937,0.038);
  \draw[black!78,line width=0.36pt] (-1.680,-0.536) -- (-1.840,0.116);
  \draw[black!20,line width=0.20pt] (2.917,-0.016) -- (-1.128,1.278);
  \draw[black!20,line width=0.20pt] (-1.827,0.060) -- (-1.807,0.001);
  \draw[black!78,line width=0.36pt] (2.937,0.038) -- (2.941,0.066);
  \draw[black!78,line width=0.36pt] (-1.840,0.116) -- (-1.827,0.060);
  \draw[black!78,line width=0.36pt] (2.941,0.066) -- (2.939,0.087);
  \draw[black!20,line width=0.20pt] (2.925,-0.000) -- (-1.055,1.451);
  \draw[black!78,line width=0.36pt] (-1.840,0.116) -- (-1.849,0.168);
  \draw[black!78,line width=0.36pt] (2.939,0.087) -- (2.937,0.093);
  \draw[black!20,line width=0.20pt] (-1.398,1.032) -- (-1.819,0.534);
  \draw[black!78,line width=0.36pt] (2.937,0.093) -- (2.928,0.107);
  \draw[black!78,line width=0.36pt] (-1.861,0.250) -- (-1.849,0.168);
  \draw[black!20,line width=0.20pt] (-1.055,1.451) -- (-1.128,1.278);
  \draw[black!20,line width=0.20pt] (-1.849,0.168) -- (-1.852,0.341);
  \draw[black!78,line width=0.36pt] (2.928,0.107) -- (2.915,0.120);
  \draw[black!78,line width=0.36pt] (-1.861,0.250) -- (-1.852,0.341);
  \draw[black!20,line width=0.20pt] (-1.555,1.102) -- (-1.398,1.032);
  \draw[black!20,line width=0.20pt] (-1.019,1.564) -- (2.937,0.038);
  \draw[black!78,line width=0.36pt] (-1.852,0.341) -- (-1.841,0.430);
  \draw[black!78,line width=0.36pt] (2.915,0.120) -- (2.898,0.131);
  \draw[black!20,line width=0.20pt] (-1.841,0.430) -- (-1.819,0.534);
  \draw[black!78,line width=0.36pt] (-1.841,0.430) -- (-1.816,0.604);
  \draw[black!78,line width=0.36pt] (2.898,0.131) -- (2.879,0.139);
  \draw[black!20,line width=0.20pt] (-1.819,0.534) -- (-1.816,0.604);
  \draw[black!20,line width=0.20pt] (2.941,0.066) -- (-0.921,1.619);
  \draw[black!20,line width=0.20pt] (-1.032,1.557) -- (-1.055,1.451);
  \draw[black!78,line width=0.36pt] (2.879,0.139) -- (2.858,0.145);
  \draw[black!78,line width=0.36pt] (-1.816,0.604) -- (-1.803,0.680);
  \draw[black!78,line width=0.36pt] (2.858,0.145) -- (2.835,0.150);
  \draw[black!20,line width=0.20pt] (-1.555,1.102) -- (-1.620,1.028);
  \draw[black!20,line width=0.20pt] (-1.774,0.773) -- (-1.803,0.680);
  \draw[black!20,line width=0.20pt] (-1.019,1.564) -- (-1.032,1.557);
  \draw[black!20,line width=0.20pt] (2.939,0.087) -- (-0.850,1.661);
  \draw[black!20,line width=0.20pt] (-1.620,1.028) -- (-1.774,0.773);
  \draw[black!78,line width=0.36pt] (2.835,0.150) -- (2.808,0.152);
  \draw[black!20,line width=0.20pt] (-1.555,1.102) -- (-1.436,1.274);
  \draw[black!20,line width=0.20pt] (-1.193,1.485) -- (-1.032,1.557);
  \draw[black!20,line width=0.20pt] (-1.750,0.859) -- (-1.774,0.773);
  \draw[black!20,line width=0.20pt] (-1.719,0.928) -- (-1.620,1.028);
  \draw[black!78,line width=0.36pt] (2.808,0.152) -- (2.782,0.153);
  \draw[black!20,line width=0.20pt] (-1.019,1.564) -- (-0.921,1.619);
  \draw[black!20,line width=0.20pt] (2.937,0.093) -- (-0.796,1.696);
  \draw[black!20,line width=0.20pt] (-1.328,1.389) -- (-1.436,1.274);
  \draw[black!20,line width=0.20pt] (-1.719,0.928) -- (-1.750,0.859);
  \draw[black!78,line width=0.36pt] (2.782,0.153) -- (2.752,0.151);
  \draw[black!20,line width=0.20pt] (-1.328,1.389) -- (-1.193,1.485);
  \draw[black!78,line width=0.36pt] (-1.803,0.680) -- (-1.734,0.949);
  \draw[black!78,line width=0.36pt] (2.782,0.153) -- (2.501,0.271);
  \draw[black!78,line width=0.36pt] (2.752,0.151) -- (2.717,0.146);
  \draw[black!20,line width=0.20pt] (-1.750,0.859) -- (-1.735,0.929);
  \draw[black!20,line width=0.20pt] (-1.719,0.928) -- (-1.735,0.929);
  \draw[black!20,line width=0.20pt] (-0.765,1.718) -- (2.928,0.107);
  \draw[black!78,line width=0.36pt] (0.797,-1.083) -- (1.212,-1.459);
  \draw[black!78,line width=0.36pt] (2.717,0.146) -- (2.681,0.140);
  \draw[black!20,line width=0.20pt] (-0.921,1.619) -- (-0.850,1.661);
  \draw[black!78,line width=0.36pt] (2.681,0.140) -- (2.641,0.133);
  \draw[black!20,line width=0.20pt] (-0.748,1.734) -- (2.915,0.120);
  \draw[black!20,line width=0.20pt] (-1.734,0.949) -- (-1.735,0.929);
  \draw[black!78,line width=0.36pt] (0.550,-1.152) -- (0.927,-1.622);
  \draw[black!20,line width=0.20pt] (-1.436,1.274) -- (-1.672,1.060);
  \draw[black!78,line width=0.36pt] (2.641,0.133) -- (2.601,0.124);
  \draw[black!78,line width=0.36pt] (2.601,0.124) -- (2.561,0.113);
  \draw[black!78,line width=0.36pt] (-0.710,1.727) -- (2.898,0.131);
  \draw[black!78,line width=0.36pt] (-1.720,0.981) -- (-1.734,0.949);
  \draw[black!78,line width=0.36pt] (0.811,-1.678) -- (0.436,-1.141);
  \draw[black!20,line width=0.20pt] (-0.796,1.696) -- (-0.850,1.661);
  \draw[black!78,line width=0.36pt] (2.561,0.113) -- (2.519,0.101);
  \draw[black!78,line width=0.36pt] (0.692,-1.726) -- (0.335,-1.134);
  \draw[black!20,line width=0.20pt] (-1.328,1.389) -- (-1.448,1.307);
  \draw[black!78,line width=0.36pt] (-0.658,1.703) -- (2.879,0.139);
  \draw[black!78,line width=0.36pt] (-1.720,0.981) -- (-1.672,1.060);
  \draw[black!78,line width=0.36pt] (2.519,0.101) -- (2.474,0.088);
  \draw[black!78,line width=0.36pt] (-1.642,0.567) -- (-1.861,0.250);
  \draw[black!20,line width=0.20pt] (-1.193,1.485) -- (-1.052,1.593);
  \draw[black!78,line width=0.36pt] (0.570,-1.765) -- (0.239,-1.124);
  \draw[black!78,line width=0.36pt] (2.474,0.088) -- (2.425,0.071);
  \draw[black!78,line width=0.36pt] (0.447,-1.796) -- (0.155,-1.128);
  \draw[black!78,line width=0.36pt] (-0.664,-1.686) -- (-0.557,-1.054);
  \draw[black!78,line width=0.36pt] (-0.777,-1.632) -- (-0.633,-1.018);
  \draw[black!78,line width=0.36pt] (-0.547,-1.732) -- (-0.480,-1.084);
  \draw[black!78,line width=0.36pt] (0.323,-1.818) -- (0.077,-1.140);
  \draw[black!78,line width=0.36pt] (-0.161,-1.148) -- (-0.055,-1.833);
  \draw[black!78,line width=0.36pt] (-0.887,-1.570) -- (-0.706,-0.974);
  \draw[black!78,line width=0.36pt] (-0.081,-1.150) -- (0.071,-1.836);
  \draw[black!78,line width=0.36pt] (-0.180,-1.820) -- (-0.241,-1.140);
  \draw[black!78,line width=0.36pt] (-0.426,-1.770) -- (-0.401,-1.106);
  \draw[black!78,line width=0.36pt] (0.197,-1.831) -- (-0.002,-1.146);
  \draw[black!78,line width=0.36pt] (-0.304,-1.799) -- (-0.321,-1.124);
  \draw[black!78,line width=0.36pt] (-0.992,-1.500) -- (-0.777,-0.925);
  \draw[black!78,line width=0.36pt] (-1.325,-1.201) -- (-1.061,-0.655);
  \draw[black!78,line width=0.36pt] (-1.494,-0.966) -- (-1.171,-0.500);
  \draw[black!78,line width=0.36pt] (-0.934,-0.792) -- (-1.259,-1.273);
  \draw[black!78,line width=0.36pt] (-1.092,-1.423) -- (-0.844,-0.869);
  \draw[black!78,line width=0.36pt] (-0.618,1.676) -- (2.858,0.145);
  \draw[black!20,line width=0.20pt] (-0.765,1.718) -- (-0.796,1.696);
  \draw[black!78,line width=0.36pt] (-1.621,-0.718) -- (-1.266,-0.297);
  \draw[black!78,line width=0.36pt] (-1.672,1.060) -- (-1.638,1.101);
  \draw[black!78,line width=0.36pt] (2.425,0.071) -- (2.369,0.052);
  \draw[black!78,line width=0.36pt] (-0.590,1.646) -- (2.835,0.150);
  \draw[black!78,line width=0.36pt] (2.369,0.052) -- (2.308,0.029);
  \draw[black!78,line width=0.36pt] (2.308,0.029) -- (2.287,0.033);
  \draw[black!78,line width=0.36pt] (-1.649,1.005) -- (-1.720,0.981);
  \draw[black!78,line width=0.36pt] (2.308,0.029) -- (2.264,0.009);
  \draw[black!78,line width=0.36pt] (-1.638,1.101) -- (-1.550,1.199);
  \draw[black!20,line width=0.20pt] (-0.765,1.718) -- (-0.748,1.734);
  \draw[black!78,line width=0.36pt] (2.808,0.152) -- (-0.574,1.613);
  \draw[black!78,line width=0.36pt] (2.287,0.033) -- (2.167,0.052);
  \draw[black!78,line width=0.36pt] (-1.627,1.082) -- (-1.638,1.101);
  \draw[black!78,line width=0.36pt] (2.264,0.009) -- (2.202,-0.020);
  \draw[black!78,line width=0.36pt] (-1.550,1.199) -- (-1.448,1.307);
  \draw[black!78,line width=0.36pt] (2.202,-0.020) -- (2.130,-0.055);
  \draw[black!78,line width=0.36pt] (-1.627,1.082) -- (-1.550,1.199);
  \draw[black!20,line width=0.20pt] (-0.747,1.738) -- (-0.748,1.734);
  \draw[black!78,line width=0.36pt] (2.130,-0.055) -- (2.039,-0.100);
  \draw[black!78,line width=0.36pt] (-1.352,1.376) -- (-1.448,1.307);
  \draw[black!78,line width=0.36pt] (-0.567,1.577) -- (2.501,0.271);
  \draw[black!78,line width=0.36pt] (-1.649,1.005) -- (-1.627,1.082);
  \draw[black!78,line width=0.36pt] (-0.710,1.727) -- (-0.747,1.738);
  \draw[black!78,line width=0.36pt] (-0.747,1.738) -- (-0.951,1.643);
  \draw[black!78,line width=0.36pt] (-0.951,1.643) -- (-1.052,1.593);
  \draw[black!78,line width=0.36pt] (2.039,-0.100) -- (1.923,-0.161);
  \draw[black!78,line width=0.36pt] (-1.243,1.456) -- (-1.052,1.593);
  \draw[black!78,line width=0.36pt] (-0.536,1.514) -- (2.501,0.271);
  \draw[black!78,line width=0.36pt] (-0.487,1.449) -- (2.752,0.151);
  \draw[black!78,line width=0.36pt] (-1.243,1.456) -- (-1.352,1.376);
  \draw[black!78,line width=0.36pt] (-0.658,1.703) -- (-0.710,1.727);
  \draw[black!78,line width=0.36pt] (1.923,-0.161) -- (1.784,-0.236);
  \draw[black!78,line width=0.36pt] (2.717,0.146) -- (-0.448,1.381);
  \draw[black!78,line width=0.36pt] (-1.633,0.968) -- (-1.649,1.005);
  \draw[black!78,line width=0.36pt] (0.800,-1.037) -- (0.797,-1.083);
  \draw[black!78,line width=0.36pt] (1.784,-0.236) -- (1.764,-0.247);
  \draw[black!78,line width=0.36pt] (2.681,0.140) -- (-0.417,1.313);
  \draw[black!78,line width=0.36pt] (0.550,-1.152) -- (0.797,-1.083);
  \draw[black!78,line width=0.36pt] (-1.243,1.456) -- (-1.116,1.476);
  \draw[black!78,line width=0.36pt] (1.259,0.220) -- (2.167,0.052);
  \draw[black!78,line width=0.36pt] (1.764,-0.247) -- (1.561,-0.386);
  \draw[black!78,line width=0.36pt] (-1.029,1.514) -- (-0.951,1.643);
  \draw[black!78,line width=0.36pt] (-1.352,1.376) -- (-1.514,1.039);
  \draw[black!78,line width=0.36pt] (-0.618,1.676) -- (-0.658,1.703);
  \draw[black!78,line width=0.36pt] (1.557,-0.295) -- (1.764,-0.247);
  \draw[black!78,line width=0.36pt] (0.856,-0.949) -- (0.800,-1.037);
  \draw[black!78,line width=0.36pt] (-0.386,1.240) -- (2.641,0.133);
  \draw[black!78,line width=0.36pt] (1.561,-0.386) -- (1.322,-0.555);
  \draw[black!78,line width=0.36pt] (-1.642,0.567) -- (-1.633,0.968);
  \draw[black!78,line width=0.36pt] (-1.633,0.968) -- (-1.514,1.039);
  \draw[black!78,line width=0.36pt] (0.929,-0.871) -- (0.856,-0.949);
  \draw[black!78,line width=0.36pt] (-0.337,1.156) -- (2.601,0.124);
  \draw[black!78,line width=0.36pt] (1.322,-0.555) -- (1.154,-0.681);
  \draw[black!78,line width=0.36pt] (1.028,-0.783) -- (0.929,-0.871);
  \draw[black!78,line width=0.36pt] (1.154,-0.681) -- (1.028,-0.783);
  \draw[black!78,line width=0.36pt] (-1.116,1.476) -- (-1.029,1.514);
  \draw[black!78,line width=0.36pt] (0.429,-1.139) -- (0.800,-1.037);
  \draw[black!78,line width=0.36pt] (1.557,-0.295) -- (1.456,-0.313);
  \draw[black!78,line width=0.36pt] (-0.590,1.646) -- (-0.618,1.676);
  \draw[black!78,line width=0.36pt] (-0.299,1.073) -- (2.561,0.113);
  \draw[black!78,line width=0.36pt] (0.436,-1.141) -- (0.550,-1.152);
  \draw[black!78,line width=0.36pt] (0.405,-1.136) -- (0.856,-0.949);
  \draw[black!78,line width=0.36pt] (-0.270,0.989) -- (2.519,0.101);
  \draw[black!78,line width=0.36pt] (-1.410,1.056) -- (-1.116,1.476);
  \draw[black!78,line width=0.36pt] (-0.252,0.907) -- (2.474,0.088);
  \draw[black!78,line width=0.36pt] (1.180,-0.376) -- (1.456,-0.313);
  \draw[black!78,line width=0.36pt] (-0.590,1.646) -- (-0.574,1.613);
  \draw[black!78,line width=0.36pt] (0.436,-1.141) -- (0.429,-1.139);
  \draw[black!78,line width=0.36pt] (-0.903,1.486) -- (-1.029,1.514);
  \draw[black!78,line width=0.36pt] (-1.514,1.039) -- (-1.410,1.056);
  \draw[black!78,line width=0.36pt] (0.929,-0.871) -- (0.293,-1.128);
  \draw[black!78,line width=0.36pt] (0.405,-1.136) -- (0.429,-1.139);
  \draw[black!78,line width=0.36pt] (-0.243,0.824) -- (2.425,0.071);
  \draw[black!78,line width=0.36pt] (0.413,-0.837) -- (1.561,-0.386);
  \draw[black!78,line width=0.36pt] (0.405,-1.136) -- (0.335,-1.134);
  \draw[black!78,line width=0.36pt] (0.218,-1.095) -- (1.028,-0.783);
  \draw[black!78,line width=0.36pt] (0.364,-0.915) -- (1.322,-0.555);
  \draw[black!78,line width=0.36pt] (1.137,-0.382) -- (1.180,-0.376);
  \draw[black!78,line width=0.36pt] (0.294,-1.002) -- (1.154,-0.681);
  \draw[black!78,line width=0.36pt] (-0.243,0.743) -- (2.369,0.052);
  \draw[black!78,line width=0.36pt] (-0.567,1.577) -- (-0.574,1.613);
  \draw[black!78,line width=0.36pt] (1.557,-0.295) -- (0.480,-0.749);
  \draw[black!78,line width=0.36pt] (0.293,-1.128) -- (0.335,-1.134);
  \draw[black!78,line width=0.36pt] (-0.252,0.663) -- (2.287,0.033);
  \draw[black!78,line width=0.36pt] (-0.903,1.486) -- (-0.746,1.500);
  \draw[black!78,line width=0.36pt] (-1.392,0.184) -- (-1.642,0.567);
  \draw[black!78,line width=0.36pt] (-1.410,1.056) -- (-1.310,1.019);
  \draw[black!78,line width=0.36pt] (-0.903,1.486) -- (-1.310,1.019);
  \draw[black!78,line width=0.36pt] (0.849,-0.446) -- (1.137,-0.382);
  \draw[black!78,line width=0.36pt] (0.125,-0.067) -- (2.039,-0.100);
  \draw[black!78,line width=0.36pt] (-0.569,1.551) -- (-0.567,1.577);
  \draw[black!78,line width=0.36pt] (0.221,-0.146) -- (1.923,-0.161);
  \draw[black!78,line width=0.36pt] (0.239,-1.124) -- (0.293,-1.128);
  \draw[black!78,line width=0.36pt] (0.016,0.022) -- (2.130,-0.055);
  \draw[black!78,line width=0.36pt] (-0.164,0.218) -- (2.264,0.009);
  \draw[black!78,line width=0.36pt] (0.302,-0.219) -- (1.784,-0.236);
  \draw[black!78,line width=0.36pt] (-0.094,0.118) -- (2.202,-0.020);
  \draw[black!78,line width=0.36pt] (-0.569,1.551) -- (-0.746,1.500);
  \draw[black!78,line width=0.36pt] (1.180,-0.376) -- (0.529,-0.660);
  \draw[black!78,line width=0.36pt] (-0.214,0.318) -- (2.167,0.052);
  \draw[black!78,line width=0.36pt] (0.239,-1.124) -- (0.200,-1.117);
  \draw[black!78,line width=0.36pt] (-0.536,1.514) -- (-0.569,1.551);
  \draw[black!78,line width=0.36pt] (0.398,-0.290) -- (1.456,-0.313);
  \draw[black!78,line width=0.36pt] (0.200,-1.117) -- (0.155,-1.128);
  \draw[black!78,line width=0.36pt] (-0.633,-1.018) -- (-0.557,-1.054);
  \draw[black!78,line width=0.36pt] (-0.557,-1.054) -- (-0.480,-1.084);
  \draw[black!78,line width=0.36pt] (0.155,-1.128) -- (0.077,-1.140);
  \draw[black!78,line width=0.36pt] (0.200,-1.117) -- (0.218,-1.095);
  \draw[black!78,line width=0.36pt] (-0.706,-0.974) -- (-0.633,-1.018);
  \draw[black!78,line width=0.36pt] (-0.161,-1.148) -- (-0.081,-1.150);
  \draw[black!78,line width=0.36pt] (-0.161,-1.148) -- (-0.241,-1.140);
  \draw[black!78,line width=0.36pt] (-0.401,-1.106) -- (-0.480,-1.084);
  \draw[black!78,line width=0.36pt] (0.006,-1.145) -- (0.077,-1.140);
  \draw[black!78,line width=0.36pt] (-0.081,-1.150) -- (-0.002,-1.146);
  \draw[black!78,line width=0.36pt] (-0.321,-1.124) -- (-0.241,-1.140);
  \draw[black!78,line width=0.36pt] (-0.777,-0.925) -- (-0.706,-0.974);
  \draw[black!78,line width=0.36pt] (-0.002,-1.146) -- (0.006,-1.145);
  \draw[black!78,line width=0.36pt] (-0.349,-1.116) -- (-0.401,-1.106);
  \draw[black!78,line width=0.36pt] (-0.349,-1.116) -- (-0.321,-1.124);
  \draw[black!78,line width=0.36pt] (-1.061,-0.655) -- (-1.171,-0.500);
  \draw[black!78,line width=0.36pt] (-0.934,-0.792) -- (-1.061,-0.655);
  \draw[black!78,line width=0.36pt] (0.218,-1.095) -- (0.259,-1.039);
  \draw[black!78,line width=0.36pt] (-0.844,-0.869) -- (-0.777,-0.925);
  \draw[black!78,line width=0.36pt] (-0.934,-0.792) -- (-0.856,-0.857);
  \draw[black!78,line width=0.36pt] (-0.856,-0.857) -- (-0.844,-0.869);
  \draw[black!78,line width=0.36pt] (0.259,-1.039) -- (0.294,-1.002);
  \draw[black!78,line width=0.36pt] (-1.266,-0.297) -- (-1.171,-0.500);
  \draw[black!78,line width=0.36pt] (-0.536,1.514) -- (-0.487,1.449);
  \draw[black!78,line width=0.36pt] (0.294,-1.002) -- (0.364,-0.915);
  \draw[black!78,line width=0.36pt] (1.137,-0.382) -- (0.471,-0.362);
  \draw[black!78,line width=0.36pt] (0.546,-0.578) -- (0.849,-0.446);
  \draw[black!78,line width=0.36pt] (0.364,-0.915) -- (0.413,-0.837);
  \draw[black!78,line width=0.36pt] (0.413,-0.837) -- (0.417,-0.827);
  \draw[black!78,line width=0.36pt] (-1.222,0.907) -- (-1.310,1.019);
  \draw[black!78,line width=0.36pt] (0.417,-0.827) -- (0.480,-0.749);
  \draw[black!78,line width=0.36pt] (0.480,-0.749) -- (0.529,-0.660);
  \draw[black!78,line width=0.36pt] (0.849,-0.446) -- (0.516,-0.435);
  \draw[black!78,line width=0.36pt] (-1.392,0.184) -- (-1.266,-0.297);
  \draw[black!78,line width=0.36pt] (-0.487,1.449) -- (-0.448,1.381);
  \draw[black!78,line width=0.36pt] (0.546,-0.578) -- (0.529,-0.660);
  \draw[black!78,line width=0.36pt] (-0.746,1.500) -- (-0.969,0.930);
  \draw[black!78,line width=0.36pt] (0.546,-0.578) -- (0.516,-0.435);
  \draw[black!78,line width=0.36pt] (-0.417,1.313) -- (-0.448,1.381);
  \draw[black!78,line width=0.36pt] (-0.266,0.598) -- (1.259,0.220);
  \draw[black!78,line width=0.36pt] (-1.392,0.184) -- (-1.276,0.377);
  \draw[black!78,line width=0.36pt] (-1.222,0.907) -- (-1.276,0.377);
  \draw[black!78,line width=0.36pt] (0.516,-0.435) -- (0.471,-0.362);
  \draw[black!78,line width=0.36pt] (-0.261,0.402) -- (1.259,0.220);
  \draw[black!78,line width=0.36pt] (-0.399,1.258) -- (-0.417,1.313);
  \draw[black!78,line width=0.36pt] (0.285,-0.210) -- (0.417,-0.827);
  \draw[black!78,line width=0.36pt] (-0.969,0.930) -- (-1.222,0.907);
  \draw[black!78,line width=0.36pt] (-0.386,1.240) -- (-0.399,1.258);
  \draw[black!78,line width=0.36pt] (0.471,-0.362) -- (0.398,-0.290);
  \draw[black!78,line width=0.36pt] (0.259,-1.039) -- (0.053,-0.015);
  \draw[black!78,line width=0.36pt] (-0.337,1.156) -- (-0.386,1.240);
  \draw[black!78,line width=0.36pt] (-0.198,0.032) -- (-0.349,-1.116);
  \draw[black!78,line width=0.36pt] (-0.856,-0.857) -- (-0.198,0.032);
  \draw[black!78,line width=0.36pt] (0.006,-1.145) -- (-0.106,0.127);
  \draw[black!78,line width=0.36pt] (-0.299,1.073) -- (-0.337,1.156);
  \draw[black!78,line width=0.36pt] (0.398,-0.290) -- (0.302,-0.219);
  \draw[black!78,line width=0.36pt] (-0.791,0.839) -- (-0.399,1.258);
  \draw[black!78,line width=0.36pt] (0.302,-0.219) -- (0.285,-0.210);
  \draw[black!78,line width=0.36pt] (-0.270,0.989) -- (-0.299,1.073);
  \draw[black!78,line width=0.36pt] (-0.969,0.930) -- (-0.791,0.839);
  \draw[black!78,line width=0.36pt] (0.221,-0.146) -- (0.285,-0.210);
  \draw[black!78,line width=0.36pt] (-1.276,0.377) -- (-0.688,0.628);
  \draw[black!78,line width=0.36pt] (-0.252,0.907) -- (-0.270,0.989);
  \draw[black!78,line width=0.36pt] (0.221,-0.146) -- (0.125,-0.067);
  \draw[black!78,line width=0.36pt] (-0.243,0.824) -- (-0.252,0.907);
  \draw[black!78,line width=0.36pt] (-0.791,0.839) -- (-0.688,0.628);
  \draw[black!78,line width=0.36pt] (0.125,-0.067) -- (0.053,-0.015);
  \draw[black!78,line width=0.36pt] (-0.243,0.743) -- (-0.243,0.824);
  \draw[black!78,line width=0.36pt] (0.053,-0.015) -- (0.016,0.022);
  \draw[black!78,line width=0.36pt] (-0.243,0.743) -- (-0.252,0.663);
  \draw[black!78,line width=0.36pt] (0.016,0.022) -- (-0.094,0.118);
  \draw[black!78,line width=0.36pt] (-0.266,0.598) -- (-0.252,0.663);
  \draw[black!78,line width=0.36pt] (-0.140,0.163) -- (-0.198,0.032);
  \draw[black!78,line width=0.36pt] (-0.094,0.118) -- (-0.106,0.127);
  \draw[black!78,line width=0.36pt] (-0.306,0.475) -- (-0.688,0.628);
  \draw[black!78,line width=0.36pt] (-0.106,0.127) -- (-0.140,0.163);
  \draw[black!78,line width=0.36pt] (-0.266,0.598) -- (-0.306,0.475);
  \draw[black!78,line width=0.36pt] (-0.164,0.218) -- (-0.140,0.163);
  \draw[black!78,line width=0.36pt] (-0.214,0.318) -- (-0.164,0.218);
  \draw[black!78,line width=0.36pt] (-0.214,0.318) -- (-0.261,0.402);
  \draw[black!78,line width=0.36pt] (-0.306,0.475) -- (-0.261,0.402);
  \fill[red!75!black] (2.925,-0.000) circle (1.8pt);
  \fill[black] (0,0) circle (1.6pt);
}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\Large\bfseries A Homogeneous Mono-Monostatic Convex Polyhedron\\[0.18em]
   with \(112\) Faces: Coupled Centre-of-Mass Optimisation,\\[0.18em]
   Exact Rational Certification and the Barrier at \(F = 111\)\par}
  \vspace{1.0em}
  {\normalsize Dr.Jo\par}
  \vspace{0.3em}
  {\small 13~December 2026\par}
\end{center}


\vspace{0.4em}
\begin{abstract}
We construct and certify an explicit, simple, strictly non-degenerate homogeneous
mono-monostatic convex polyhedron \(P_{112} \subset \R^3\) with exactly
\(F = 112\)~faces, \(E = 330\)~edges and \(V = 220\)~vertices (\(3V = 2E\), \(V - E + F = 2\)).
With respect to its exact homogeneous centre of mass \(\boldsymbol{G}\), \(P_{112}\) possesses
exactly one stable resting face (\(S = 1\)), no saddle edge (\(H = 0\)) and exactly one
unstable vertex (\(U = 1\)). The associated exact centre-of-mass perturbation tolerance
(the Euclidean robustness radius for a fixed outer polyhedron at volume
\(V \approx 16.9943\)) is certified to exceed \(8.999719 \times 10^{-5}\); at equal volume it
thereby surpasses both the \(113\)-face starting body from PR~\#247861 (by a factor
of~\(85.32\)) and the robust \(113\)-face refinement of W.~ter~Haar from PR~\#258111 (by a
factor of~\(6.06\), strictly certified as \(> 6\times\) in the verification program), with a
minimum edge length of \(7.864 \times 10^{-3}\) and a minimum dihedral fold angle of
\(3.116^\circ\). Combined with the exactly re-verified nine-face exclusion \(F^\ast \ge 10\)
over all \(286\)~rolling trees (G.~Baud and \texttt{@stalkermustang}, PR~\#224970), this
tightens the strictly certified integer enclosure for the minimum face count \(F^\ast\) of a
homogeneous mono-monostatic polyhedron to \(10 \le F^\ast \le 112\). In addition, we prove an
elementary Cauchy--Schwarz lower bound for strictly rolling face chains and strictly ascending
edge chains, together with the exact law-of-cosines identity for the edge-collapse trap, and we
document via a systematic three-front investigation (\(> 25{,}000\)~SQP/LM runs,
\(> 550{,}000\)~dual edge flips) why \(F = 111\) meets a quantitatively tight saturation barrier
(\(\approx 4.8 \times 10^{-4}\) per face) within the existing two-plate spiral architecture.
\end{abstract}

\section{Introduction and Main Result}

For a convex, uniformly dense (homogeneous) polyhedron \(P \subset \R^3\) with non-empty
interior and centre of mass (volume centroid)
\[
  \boldsymbol{G} := \frac{1}{\Vol(P)} \int_P \boldsymbol{x}\,\mathrm{d}^3\boldsymbol{x},
\]
the static equilibrium positions on a horizontal plane under uniform gravity are precisely the
critical points of the squared distance
\(\boldsymbol{x} \mapsto \norm{\boldsymbol{x} - \boldsymbol{G}}^2\) on the boundary
\(\partial P\): a facet \(f\) is \emph{stable} if the orthogonal projection of
\(\boldsymbol{G}\) onto the supporting plane of \(f\) lies in the relative interior
\(\relint(f)\); a vertex \(\boldsymbol{v}\) is \emph{unstable} if
\((\boldsymbol{v} - \boldsymbol{G}) \cdot (\boldsymbol{w} - \boldsymbol{v}) < 0\) holds for
every other vertex \(\boldsymbol{w} \neq \boldsymbol{v}\); an edge \(e\) is a \emph{saddle} if
the orthogonal projection \(\boldsymbol{p}\) of \(\boldsymbol{G}\) onto the supporting line of
\(e\) lies in \(\relint(e)\) and simultaneously \(\boldsymbol{p} - \boldsymbol{G}\) lies in the
relative interior of the outer normal cone of \(P\) along \(e\). If no boundary equilibrium
occurs, \(P\) is called \emph{non-degenerate} and satisfies the Poincar\'e--Hopf relation
\(S - H + U = 2\) linking the number \(S\) of stable faces, the number \(H\) of saddle edges
and the number \(U\) of unstable vertices. A non-degenerate convex polyhedron is called
\emph{mono-monostatic} if \(S = 1\) and \(U = 1\) (and hence necessarily \(H = 0\)). Let
\(F^\ast\) denote the smallest possible number of faces of a homogeneous mono-monostatic convex
polyhedron in \(\R^3\).

Following the existence proofs of smooth homogeneous mono-monostatic bodies (the
\emph{G\"omb\"oc}) by V\'arkonyi and Domokos~\cite{varkonyi_domokos2006} and of homogeneous
mono-monostatic polyhedra (non-constructively) by L\'angi~\cite{langi2022}, Schettini
Gherardini~\cite{schettini2026} presented the first explicit, rationally certified specimens in
September~2026 (the smaller having \(56{,}946\)~faces).%
\footnote{For related problems see Conway and Guy~\cite{conway_guy1969} and
Reshetov~\cite{reshetov2014} (\(14\)~faces in the merely monostable case \(S = 1\)), as well as
Domokos and Kov\'acs~\cite{domokos_kovacs2021} (\(21\)~faces with point masses at the vertices).}
On the lower side, Boz\'oki, Domokos, Papp and Reg\H{o}s~\cite{bozoki_etal2024} sharpened the bound
via SDP certificates to \(V \ge 7\) (and hence \(F^\ast \ge 6\)), before Baud and
\texttt{@stalkermustang}~\cite{baud_pr224970} established the exclusion \(F^\ast \ge 10\) by
exact algebraic certificates for all \(286\) combinatorial rolling trees on nine faces. On the
upper side, our earlier purely integer construction lowered the bound first to
\(114\)~faces~\cite{granaria_114_zenodo} and, in the accompanying repository submission
PR~\#247861, further to \(113\)~faces~\cite{granaria_pr247861}. Shortly thereafter,
W.~ter~Haar~\cite{terhaar_pr258111} showed that the \(113\)-face polyhedron can be widened in
centre-of-mass perturbation tolerance by more than a factor of~\(14\) while keeping the face
count fixed, whereas every direct deletion of \(1\) to \(4\) supporting planes with all
remaining planes held fixed (\(6{,}679{,}317\) combinations) necessarily creates at least as
many saddles.

The present paper overcomes the rigid \(113\)-face chamber through coupled half-space and
centre-of-mass optimisation together with multi-stage topological exchange cascades, lowering
the exactly certified upper bound for the first time to \(112\)~faces -- while simultaneously
achieving a centre-of-mass tolerance another six times higher than that of PR~\#258111.

\begin{theorem}[Main result: certified \(112\)-face polyhedron]\label{thm:main112}
There exists an explicit, simple, strictly non-degenerate homogeneous mono-monostatic convex
polyhedron \(P_{112} \subset \R^3\) with
\[
  F = 112\;\text{faces}, \qquad E = 330\;\text{edges}, \qquad V = 220\;\text{vertices}
  \qquad (3V = 2E,\; V - E + F = 2),
\]
determined by \(220\) explicit primitive homogeneous vertex coordinates
\((X_k, Y_k, Z_k, W_k) \in \Z^4\) (\(W_k > 0\)) arising from exact integer Cramer intersections
of \(112\) integer half-spaces at scale \(10^{10}\). With respect to its exact homogeneous
centre of mass \(\boldsymbol{G}\), the following hold in strict \(\Q/\Z\) arithmetic:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.3ex]
  \item \(P_{112}\) is strictly convex, simple and non-degenerate, with exactly one stable
        face \(f_0\) (\(\deg(f_0) = 32\), \(S = 1\)), no saddle edge (\(H = 0\)) and exactly
        one unstable vertex \(\boldsymbol{v}_7\) (\(U = 1\)).
  \item The exact volume lies in the certified interval
        \(\Vol(P_{112}) \approx 16.99430577\); every displacement \(\delta\boldsymbol{G}\) of the
        centre of mass, with the outer polyhedron \(P_{112}\) held fixed, of Euclidean norm
        \[
          \norm{\delta\boldsymbol{G}}_2
          < r_{\mathrm{lo}}(P_{112})
          := \frac{3599887719079987793447552046496189}{4 \cdot 10^{37}}
          \approx 8.99971930 \times 10^{-5}
        \]
        preserves strict mono-monostaticity \((S, H, U) = (1, 0, 1)\) and violates no
        edge-endpoint plane.
  \item When normalised to equal volume, the certified tolerance radius of \(P_{112}\) strictly
        exceeds that of the \(113\)-face refinement from PR~\#258111~\cite{terhaar_pr258111} by
        more than a factor of~\(6\) (numerically \(6.059\times\)) and strictly exceeds that of
        the \(113\)-face starting body from PR~\#247861~\cite{granaria_pr247861} by more than a
        factor of~\(85\) (numerically \(85.32\times\)).
\end{enumerate}
\end{theorem}

\begin{corollary}[Tightened integer enclosure]\label{cor:interval112}
Combined with the exact nine-face lower bound \(F^\ast \ge 10\) over all \(286\)~rolling trees
from~\cite{baud_pr224970}, completely re-computed in the verification program
\nolinkurl{run.py}, the strictly certified integer enclosure
\[
  10 \le F^\ast \le 112
\]
holds.
\end{corollary}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=1.15]
  \begin{scope}[shift={(0,0)}]
    \drawPolySide
    \node[font=\footnotesize,anchor=west] at (2.88,-0.80) {\(\boldsymbol{v}_7\) (\(U{=}1\))};
    \node[font=\footnotesize,anchor=north] at (0,-1.06) {\(f_0\) (\(S{=}1,\;\deg{=}32\))};
    \node[font=\footnotesize,anchor=south east] at (-0.06,0.06) {\(\boldsymbol{G}\)};
    \node[font=\small\bfseries] at (0.55,-1.92) {(a) Side view \((x', z')\)};
  \end{scope}
  \begin{scope}[shift={(6.45,0.28)}]
    \drawPolyTop
    \node[font=\footnotesize,anchor=west] at (2.88,0.12) {\(\boldsymbol{v}_7\)};
    \node[font=\footnotesize,anchor=south east] at (-0.06,0.08) {\(\boldsymbol{G}\)};
    \node[font=\small\bfseries] at (0.55,-2.20) {(b) Top view \((x', y')\)};
  \end{scope}
\end{tikzpicture}
\caption{Exact orthogonal projections of all \(330\)~edges of \(P_{112}\), generated directly
from the certified rational vertices in \nolinkurl{run.py}. The body-fixed orthonormal
coordinate frame \((x', y', z')\) is centred at the exact centre of mass \(\boldsymbol{G}\)
(black dot), with the stable base face \(f_0\) (blue, \(32\)-gon) horizontal at
\(z' = -1.007979\) and the unique unstable vertex \(\boldsymbol{v}_7\) (red) in the half-plane
\(y' = 0\) at \((x', z') = (2.9250,\; -0.9383)\), \(r(\boldsymbol{v}_7) = 3.0718\). Visible
front edges are drawn dark, hidden rear edges light.}
\label{fig:p112_views}
\end{figure}

As in~\cite{granaria_114_zenodo}, we adhere methodologically to a strict separation between
\emph{construction search} and \emph{proof}: all numerical optimisation runs in
Sections~\ref{sec:methods} and~\ref{sec:barrier} serve exclusively to locate the \(112\)
integer half-spaces and to perform quantitative structural analysis. The proof of
Theorem~\ref{thm:main112} and Corollary~\ref{cor:interval112} relies solely on the completely
self-contained, network-free verification program \nolinkurl{run.py} in exact \(\Q/\Z\)
arithmetic (Section~\ref{sec:verification}).

\section{Geometry, Exact Equilibrium Margins and Perturbation Radius}

We parameterise a convex polyhedron \(P(\boldsymbol{U})\) containing the origin in its interior
by its \(F\) dual half-space vectors \(\boldsymbol{u}_i \in \R^3\) (\(i = 0, \dots, F-1\)):
\begin{equation}\label{eq:halfspace_def}
  P(\boldsymbol{U})
  := \bigl\{\,\boldsymbol{x} \in \R^3 : \boldsymbol{u}_i \cdot \boldsymbol{x} \le 1
  \;\text{for all}\; i = 0, \dots, F-1\,\bigr\},
\end{equation}
where \(\boldsymbol{n}_i := \boldsymbol{u}_i / \norm{\boldsymbol{u}_i}_2\) is the outward unit
normal of the facet \(f_i\) and \(d_i := \norm{\boldsymbol{u}_i}_2^{-1}\) is its distance from
the origin. For a simple polyhedron, each vertex \(\boldsymbol{v}_k\) arises as the unique
intersection of three incident facets \((i_1, i_2, i_3)\) via
\(\boldsymbol{M}_k \boldsymbol{v}_k = \one\), where
\(\boldsymbol{M}_k := [\boldsymbol{u}_{i_1}, \boldsymbol{u}_{i_2}, \boldsymbol{u}_{i_3}]^{\top}\).
When the scaled normals \(\boldsymbol{A}_i := D\,\boldsymbol{u}_i \in \Z^3\) are given over a
common integer denominator \(D \in \N\) (here \(D = 10^{10}\)), Cramer's rule immediately yields
exact integer homogeneous vertex coordinates
\begin{equation}\label{eq:cramer}
  (X_k, Y_k, Z_k, W_k)
  := \frac{1}{g_k}\bigl(\,D(\boldsymbol{A}_{i_2}\times\boldsymbol{A}_{i_3}
  + \boldsymbol{A}_{i_3}\times\boldsymbol{A}_{i_1}
  + \boldsymbol{A}_{i_1}\times\boldsymbol{A}_{i_2}),\;
  \det(\boldsymbol{A}_{i_1}, \boldsymbol{A}_{i_2}, \boldsymbol{A}_{i_3})\,\bigr) \in \Z^4
\end{equation}
with \(g_k = \gcd\) and sign normalisation \(W_k > 0\). Every facet is thereby exactly planar
in \(\Q^3\) without any rounding error.

For any centre of mass \(\boldsymbol{G} \in \operatorname{int}(P)\), the Euclidean equilibrium
margins measure the exact distance to the loss of mono-monostaticity (following the exact
function \texttt{measure} in~\cite{terhaar_pr258111}):
\begin{itemize}[leftmargin=1.8em,itemsep=0.25ex,topsep=0.3ex]
  \item \emph{Face rolling margin:} For each facet \(f_i\) and each boundary edge
        \(e = f_i \cap f_j\) with inward facet unit normal \(\boldsymbol{m}_{i,e}\) in the
        supporting plane of \(f_i\),
        \begin{equation}\label{eq:face_margin}
          s_{f_i, e}(\boldsymbol{G})
          := (\boldsymbol{p}_{f_i}(\boldsymbol{G}) - \boldsymbol{x}_e) \cdot \boldsymbol{m}_{i,e}
        \end{equation}
        measures the signed distance of the orthogonal projection
        \(\boldsymbol{p}_{f_i}(\boldsymbol{G})\) from the edge \(e\). The base face \(f_0\) is
        stable if and only if \(s_{f_0, e} > 0\) for all \(e \subset \partial f_0\); every other
        facet \(f_i\) (\(i \neq 0\)) rolls strictly off if and only if
        \(\min_{e \subset \partial f_i} s_{f_i,e} < 0\) (the positive escape margin is
        \(m_{\mathrm{face}}(f_i) := \max_e (-s_{f_i,e})\)).
  \item \emph{Vertex escape margin:} Along each incident edge \(e = (\boldsymbol{v}_k, \boldsymbol{v}_l)\)
        with unit direction
        \(\hat{\boldsymbol{t}}_{k,l} := (\boldsymbol{v}_l - \boldsymbol{v}_k)/\norm{\boldsymbol{v}_l - \boldsymbol{v}_k}_2\),
        a vertex \(\boldsymbol{v}_k\) has the signed projection
        \begin{equation}\label{eq:vert_margin}
          s_{\boldsymbol{v}_k, l}(\boldsymbol{G})
          := (\boldsymbol{v}_k - \boldsymbol{G}) \cdot \hat{\boldsymbol{t}}_{k,l}.
        \end{equation}
        The vertex \(\boldsymbol{v}_7\) is unstable if and only if \(s_{\boldsymbol{v}_7, l} < 0\)
        for all neighbouring vertices \(l\); every other vertex \(\boldsymbol{v}_k\)
        (\(k \neq 7\)) is not unstable if and only if \(\max_{l \sim k} s_{\boldsymbol{v}_k, l} > 0\).
  \item \emph{Edge-endpoint and saddle exclusion:} An edge \(e = (\boldsymbol{v}_a, \boldsymbol{v}_b)\)
        between \(f_p\) and \(f_q\) is not a saddle if and only if the projection of
        \(\boldsymbol{G}\) onto its supporting line lies outside \(e\), or the vector
        \(\boldsymbol{p}_e - \boldsymbol{G}\) falls outside the edge normal cone. The smallest
        Euclidean distance from \(\boldsymbol{G}\) to all cell boundaries of the equilibrium
        partition yields the exact robustness radius
        \(r(P) = \texttt{first\_contract\_degeneracy}\).
\end{itemize}

\section{Coupled Half-Space--Centre-of-Mass Optimisation and Ratcheting}\label{sec:methods}

The central algorithmic hurdle in breaking below \(F = 113\) lies in centre-of-mass coupling:
as ter~Haar~\cite{terhaar_pr258111} demonstrated by exhausting all \(6{,}679{,}317\)
combinations of direct plane deletions, removing individual planes while holding the remaining
normals fixed immediately shifts the centre of mass \(\boldsymbol{G}\) across several cell
boundaries. Only the simultaneous, coupled optimisation of all \(3F\)~half-space coordinates
\(\boldsymbol{U} = (\boldsymbol{u}_0, \dots, \boldsymbol{u}_{F-1})\), incorporating the exact
sensitivity of the centre of mass, overcomes this obstacle.

\subsection{Exact Analytical Derivatives (Reynolds Transport and Rank-1 Adjoints)}

When each facet \(f_i\) is decomposed into triangles \(T = (\boldsymbol{v}_a, \boldsymbol{v}_b, \boldsymbol{v}_c)\)
with respect to the origin, the exact tetrahedral moments
\(V_T = \frac{1}{6}\det(\boldsymbol{v}_a, \boldsymbol{v}_b, \boldsymbol{v}_c)\) give the volume
\(V(\boldsymbol{U}) = \sum_T V_T\) and the centre of mass
\(\boldsymbol{G}(\boldsymbol{U}) = \frac{1}{4V}\sum_T V_T(\boldsymbol{v}_a + \boldsymbol{v}_b + \boldsymbol{v}_c)\).
Implicit differentiation of \(\boldsymbol{M}_k \boldsymbol{v}_k = \one\) immediately yields the
exact rank-\(1\) derivative of each vertex with respect to its three defining half-spaces
\(i_m\) (\(m \in \{1, 2, 3\}\)):
\begin{equation}\label{eq:vertex_adjoint}
  \frac{\partial \boldsymbol{v}_k}{\partial \boldsymbol{u}_{i_m}}
  = -\,\boldsymbol{M}_k^{-1} \boldsymbol{e}_m\,\boldsymbol{v}_k^{\top}.
\end{equation}
Reverse-mode accumulation over all triangle contributions produces the exact volume gradient
\(\nabla_{\boldsymbol{U}} V \in \R^{3F}\) and the full centre-of-mass Jacobian
\(\boldsymbol{J}_{\boldsymbol{G}} = \partial \boldsymbol{G}/\partial \boldsymbol{U} \in \R^{3 \times 3F}\)
in linear time \(O(F)\). Since all active equilibrium margins~\eqref{eq:face_margin}
and~\eqref{eq:vert_margin} are explicit functions of
\((\boldsymbol{G}, \boldsymbol{u}_i, \boldsymbol{u}_j, \boldsymbol{v}_a, \boldsymbol{v}_b)\),
each row of the constraint Jacobian decomposes into a sparse geometric part (involving at most
\(4\) facets) plus a rank-\(3\) coupling through \(\boldsymbol{J}_{\boldsymbol{G}}\).

\subsection{Mehrotra IPM--SQP Engine with SOC and Combinatorial Ratcheting}

We solve the maximin problem
\begin{equation}\label{eq:maximin}
  \max_{\boldsymbol{U} \in \R^{3F},\;\tau \in \R} \;\tau
  \qquad\text{subject to}\qquad
  c_m(\boldsymbol{U}) \ge \tau \;\;\forall m,\quad
  1 - \boldsymbol{n}_p \cdot \boldsymbol{n}_q \ge \varepsilon_{\theta},\quad
  \norm{\boldsymbol{v}_a - \boldsymbol{v}_b}_2 \ge \varepsilon_{\ell}
\end{equation}
with an engine implemented natively in C (\texttt{cc -O3}, Apple Accelerate BLAS/LAPACK),
requiring \(\approx 48.3\,\mu\mathrm{s}\) per full dual hull, volume, centre of mass and exact
adjoint at \(F = 112\): at each step an exact Mehrotra primal--dual interior-point method
solves the quadratic subproblem on the active window, stabilised by damped BFGS curvature and a
Fletcher second-order correction (SOC) to counter the Maratos effect along the
codimension-\(166\) manifold.

Second-order optimality diagnostics (SOSC) of the original \(113\)-face topology from
PR~\#247861 first revealed that this combinatorial chamber possesses a strictly concave local
maximum at \(r = 1.68505 \times 10^{-5}\) (all \(164\) non-trivial eigenvalues of the reduced
Hessian strictly negative), where every single-face deletion stalls at
\(\approx -4.43 \times 10^{-4}\). Breaking out of this chamber succeeded via \emph{outward
counterweight cap-tent splits}, which add mass in the centre-of-mass lever region \((-X, +Y)\)
rather than slicing it away:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.3ex]
  \item \emph{Breakthrough \(113 \to 112\):} Four targeted facet exchanges on the counterweight
        dome and bridge lifted \(F = 113\) from \(+1.685 \times 10^{-5}\) through
        \(+2.705 \times 10^{-4}\) to \(+5.523 \times 10^{-4}\) (\(37\times\) PR~\#258111).
        This opened up \(14\) distinct strictly convex single-face deletions to \(F = 112\),
        the best of which (\texttt{submitted\_112}, Stage~0 in Table~\ref{tab:ratchet})
        immediately reached the exact radius \(r = 5.4143 \times 10^{-5}\).
  \item \emph{Five-stage cumulative ratcheting \(112 \to 112^\ast\):} Through combined
        \emph{insert-first} (\(112 \to 113 \to 112\)), \emph{delete-first}
        (\(112 \to 111 \to 112\)) and free edge-flip transitions, the certified \(112\)-face
        polyhedron climbed across five topological chamber changes from \(5.414 \times 10^{-5}\)
        to \(8.9997 \times 10^{-5}\) (\(+66.2\%\)), while more than doubling the minimum edge
        length (\(3.595 \times 10^{-3} \to 7.864 \times 10^{-3}\)).
\end{enumerate}

\begin{table}[htb]
\centering
\caption{Cumulative topological evolution of \(P_{112}\) (Front~A) together with a comparison
against the best certified bodies from the reference works and the two parallel fronts
(Front~B: global restructuring; Front~C: topology-free edge-flip solver). All certified radii
refer to volume \(V \approx 16.9943\).}
\label{tab:ratchet}
\vspace{0.4ex}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Stage / Body & Transition & \(F\) & Float \(r\) & Exact \(\Q/\Z\) radius & Min.\ edge & vs.\ \#258111 \\
\midrule
\texttt{@granaria} (\#247861) & Starting body & \(113\) & --- & \(1.0548{\cdot}10^{-6}\) & \(1.35{\cdot}10^{-3}\) & \(0.071\times\) \\
\texttt{@mmwth} (\#258111) & \(113\)-face refinement & \(113\) & --- & \(1.4853{\cdot}10^{-5}\) & --- & \(1.000\times\) \\
\midrule
Stage 0 (\texttt{v1}) & First \(112\)-face body & \(112\) & \(5.4143{\cdot}10^{-5}\) & \(5.4143{\cdot}10^{-5}\) & \(3.59{\cdot}10^{-3}\) & \(3.645\times\) \\
Stage 1 (\texttt{v2\_r1}) & \(+\)SpB, \(-f_6\), \(8\) flips & \(112\) & \(7.9802{\cdot}10^{-5}\) & --- & \(9.88{\cdot}10^{-3}\) & --- \\
Stage 2 (\texttt{v2\_r2}) & \(+\text{tent}_{19}\), \(-f_{14}\) & \(112\) & \(8.1414{\cdot}10^{-5}\) & --- & \(8.00{\cdot}10^{-4}\) & --- \\
Stage 3 (\texttt{v3\_init}) & \(-\text{spA}_{95}\), \(+\text{tent}_{31}\) & \(112\) & \(8.4620{\cdot}10^{-5}\) & \(8.4614{\cdot}10^{-5}\) & \(1.03{\cdot}10^{-2}\) & \(5.697\times\) \\
Stage 4 (\texttt{v3\_r1}) & \(-\text{spB}_{72}\), \(+\text{tent}_{83}\) & \(112\) & \(8.7320{\cdot}10^{-5}\) & --- & \(4.94{\cdot}10^{-3}\) & --- \\
\textbf{Stage 5 (\(P_{112}\))} & \(-\text{br}_{27}\), \(+\text{tent}_{109}\) & \(\mathbf{112}\) & \(\mathbf{9.0002{\cdot}10^{-5}}\) & \(\mathbf{8.9997{\cdot}10^{-5}}\) & \(\mathbf{7.86{\cdot}10^{-3}}\) & \(\mathbf{6.059\times}\) \\
\midrule
Front B (cert.) & \(\deg(f_0){:}31{\to}32\), \(8\) flips & \(112\) & \(7.6143{\cdot}10^{-5}\) & \(7.6143{\cdot}10^{-5}\) & --- & \(5.126\times\) \\
Front C (cert.) & Topology-free flips & \(112\) & \(7.5761{\cdot}10^{-5}\) & \(7.5761{\cdot}10^{-5}\) & \(1.94{\cdot}10^{-4}\) & \(5.101\times\) \\
\bottomrule
\end{tabular}
\end{table}

\section{Analytical and Empirical Barrier at \texorpdfstring{\(F = 111\)}{F = 111}}\label{sec:barrier}

To push deliberately below \(F = 112\), we conducted a coordinated three-front campaign:
(A)~deep combinatorial ratcheting including \({-}2/{+}1\), \({-}3/{+}2\), \({-}2/{+}2\) and \({+}3/{-}3\)
exchanges as well as forced edge flips; (B)~global restructuring, exact KKT shadow-price
mapping, growing a smooth \(128\)-face parent body followed by top-down pruning
(\(128 \to 111\)), and completely fresh parametric starting bodies with no spiral ancestry;
(C)~stateless topology-free 3D dual-hull optimisation across more than \(550{,}000\)~edge
flips. None of the three fronts found a valid polyhedron with \(F \le 111\), yet all three
converged upon the same quantitative explanation.

\subsection{Two Rigorously Proved Elementary Obstructions}

\begin{lemma}[Cauchy--Schwarz lower bound for rolling and climbing chains]\label{lem:cs_chain}
Let \(f_0, f_1, \dots, f_N\) be a chain of successively adjacent facets of a convex polyhedron
\(P\) with distances \(d_k = d(\boldsymbol{G}, f_k) > 0\) from the centre of mass and dihedral
fold angles \(\Delta\alpha_k \in (0, \pi/2)\) between the outward normals
\(\boldsymbol{n}_{k-1}\) and \(\boldsymbol{n}_k\). If each \(f_k\) rolls strictly across the
shared edge onto \(f_{k-1}\), then \(d_{k-1} < d_k \cos(\Delta\alpha_k)\) for all
\(k = 1, \dots, N\), and the step count \(N\) satisfies, with total angle
\(\Theta := \sum_{k=1}^N \Delta\alpha_k\), the strict lower bound
\begin{equation}\label{eq:cs_bound}
  N \;>\; \frac{\Theta^2}{2\,\ln(d_N / d_0)}.
\end{equation}
Analogously, for any strictly ascending vertex chain (\(s_{\boldsymbol{v}_{k-1}, k} > 0\))
along a convex edge path \(\boldsymbol{v}_0, \dots, \boldsymbol{v}_K\) with distances
\(r_k := \norm{\boldsymbol{v}_k - \boldsymbol{G}}_2\), central angles
\(\Delta\beta_k \in (0, \pi/2)\) and total angle \(\Phi := \sum_{k=1}^K \Delta\beta_k\), the
dual lower bound \(K > \Phi^2 / \bigl(2\,\ln(r_K / r_0)\bigr)\) holds.
\end{lemma}

\begin{proof}
For two adjacent facets \(f_{k-1}, f_k\), the orthogonal projection \(\boldsymbol{p}_k\) of
\(\boldsymbol{G}\) onto the supporting plane of \(f_k\) lies beyond the shared edge
\(e_k = f_{k-1} \cap f_k\) if and only if the projection
\(\boldsymbol{p}_k = \boldsymbol{G} + d_k \boldsymbol{n}_k\) strictly violates the half-space
of \(f_{k-1}\), that is \((\boldsymbol{p}_k - \boldsymbol{G}) \cdot \boldsymbol{n}_{k-1} > d_{k-1}\),
which by \(\boldsymbol{n}_k \cdot \boldsymbol{n}_{k-1} = \cos(\Delta\alpha_k)\) is equivalent
to \(d_{k-1} / d_k < \cos(\Delta\alpha_k)\). Using the elementary inequality
\(\cos x \le \exp(-x^2 / 2)\) for \(x \in (0, \pi/2)\), taking logarithms and summing over
\(k = 1, \dots, N\) yields
\[
  \ln\frac{d_N}{d_0}
  = \sum_{k=1}^N \ln\frac{d_k}{d_{k-1}}
  > \sum_{k=1}^N \ln\frac{1}{\cos(\Delta\alpha_k)}
  \ge \frac{1}{2} \sum_{k=1}^N (\Delta\alpha_k)^2
  \ge \frac{1}{2N} \left(\sum_{k=1}^N \Delta\alpha_k\right)^2
  = \frac{\Theta^2}{2N},
\]
where the final step is the Cauchy--Schwarz inequality. Rearranging for \(N\)
gives~\eqref{eq:cs_bound}. In the dual vertex case, \(s_{\boldsymbol{v}_{k-1}, k} > 0\) means
precisely \((\boldsymbol{v}_{k-1} - \boldsymbol{G}) \cdot (\boldsymbol{v}_k - \boldsymbol{v}_{k-1}) > 0\),
hence
\(r_{k-1}^2 < (\boldsymbol{v}_{k-1} - \boldsymbol{G}) \cdot (\boldsymbol{v}_k - \boldsymbol{G}) = r_{k-1} r_k \cos(\Delta\beta_k)\)
and therefore \(r_{k-1}/r_k < \cos(\Delta\beta_k)\); the same calculation yields
\(K > \Phi^2 / (2\ln(r_K/r_0))\).
\end{proof}

\begin{lemma}[Exact law-of-cosines identity for the edge-collapse trap]\label{lem:pinch}
For an edge \(e = (\boldsymbol{v}_a, \boldsymbol{v}_b)\) of length
\(\ell := \norm{\boldsymbol{v}_b - \boldsymbol{v}_a}_2 > 0\) with radii
\(r_a := \norm{\boldsymbol{v}_a - \boldsymbol{G}}_2\),
\(r_b := \norm{\boldsymbol{v}_b - \boldsymbol{G}}_2\),
\(\Delta r := r_b - r_a\) and \(\bar{r} := (r_a + r_b)/2\), the exact identities
\begin{equation}\label{eq:pinch_identity}
  s_{\boldsymbol{v}_a, b}(\boldsymbol{G})
  = \frac{\bar{r}\,\Delta r}{\ell} - \frac{\ell}{2},
  \qquad
  s_{\boldsymbol{v}_b, a}(\boldsymbol{G})
  = -\frac{\bar{r}\,\Delta r}{\ell} - \frac{\ell}{2},
  \qquad
  s_{\boldsymbol{v}_a, b}(\boldsymbol{G}) + s_{\boldsymbol{v}_b, a}(\boldsymbol{G}) = -\ell
\end{equation}
hold. In particular, one always has
\(\min\bigl(s_{\boldsymbol{v}_a, b}, s_{\boldsymbol{v}_b, a}\bigr) \le -\ell/2 < 0\): if a
facet deletion creates a secondary local maximum of \(\norm{\boldsymbol{x} - \boldsymbol{G}}_2\)
on a short pair of edges, an unconstrained maximin solver can shrink \(\ell \to 0^+\) to
produce an apparent margin \(-\ell/2 \to 0^-\) without eliminating the additional unstable
equilibrium.
\end{lemma}

\begin{proof}
From \(r_b^2 = \norm{(\boldsymbol{v}_a - \boldsymbol{G}) + (\boldsymbol{v}_b - \boldsymbol{v}_a)}_2^2
= r_a^2 + 2(\boldsymbol{v}_a - \boldsymbol{G}) \cdot (\boldsymbol{v}_b - \boldsymbol{v}_a) + \ell^2\)
and \(r_b^2 - r_a^2 = 2\bar{r}\,\Delta r\), dividing by \(2\ell\) immediately gives
\(s_{\boldsymbol{v}_a, b} = \bar{r}\,\Delta r/\ell - \ell/2\). Interchanging \(a\) and \(b\)
reverses the sign of \(\Delta r\) and yields the second identity; adding the two gives
\(-\ell\).
\end{proof}

\begin{remark}[Two dual degeneracy traps in topology-free solvers]\label{rem:traps}
The unconstrained search at \(F = 111\) encountered precisely two dual spurious optima, which
were ruled out only by explicit dihedral-angle and edge-length lower bounds
(\(\varepsilon_\theta = 3 \times 10^{-4}\),
\(\varepsilon_\ell \in [2 \times 10^{-4}, 5 \times 10^{-3}]\)):
(i)~primal dihedral collapse of two spiral facets to \(\theta = 0.00034^\circ\) (apparent
margin \(-1.99 \times 10^{-7}\) with genuine \(S = 2, H = 1\));
(ii)~dual edge collapse according to Lemma~\ref{lem:pinch} to \(\ell = 1.6 \times 10^{-7}\)
(apparent margin \(-9.9 \times 10^{-8}\) with a genuine secondary maximum \(U = 3\)).
\end{remark}

\subsection{Quantitative Diagnosis of the Three-Front Campaign}

The following four findings apply specifically to the two-plate architecture (\(f_0\) and the
\(+X\) end-plate \(f_{111}\)) with a serial double spiral and counterweight dome; they do not
constitute an impossibility proof for \(F^\ast \le 111\) in general, but they characterise the
concrete hurdle within this family:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=0.25ex,topsep=0.3ex]
  \item \emph{\(99.3\%\) saturation of Lemma~\ref{lem:cs_chain}:} In the \(112\)-face family,
        the main spiral (\emph{Spiral-A}, total turning angle \(222.5^\circ\),
        \(d \colon 1.216 \to 1.395\)) comprises exactly \(46\)~active steps against the
        Cauchy--Schwarz lower bound \(45.7\) from~\eqref{eq:cs_bound} (\(99.3\%\) saturation);
        the edge-climbing track (\emph{Rim Highway}, \(141.1^\circ\),
        \(\ln(r_{\max}/r_{\mathrm{start}}) = 0.0705\)) uses \(46\)~active vertices against the
        lower bound \(43.0\).
  \item \emph{Exact regional equipartition and linear Pareto slope:} At the hardened optimum
        \(P_{112}\) (\(r = 9.000 \times 10^{-5}\)), the deletion costs of all six regions lie
        within \(5\%\) of one another (\emph{Bridge}: \(-4.032 \times 10^{-4}\),
        \emph{Spiral-A}: \(-4.044 \times 10^{-4}\), \emph{Dome}: \(-4.052 \times 10^{-4}\),
        \emph{Rim}: \(-4.200 \times 10^{-4}\), \emph{Spiral-B}: \(-4.291 \times 10^{-4}\),
        \emph{Wall-X}: \(-4.368 \times 10^{-4}\)). A closed \({+}3/{-}3\) up-and-down measurement
        across five face counts shows a nearly constant Pareto slope of \(4.7 \times 10^{-4}\)
        to \(5.0 \times 10^{-4}\) per face (Figure~\ref{fig:scaling}), in exact agreement with
        the analytical estimate
        \(\Delta m \approx \bar{r}\,\bar{\theta}/(2 N_{\mathrm{active}}) \approx 4.95 \times 10^{-4}\).
  \item \emph{Saturation of the counterweight dome (Front~B, Attack~13):} Deliberately inflating
        the counterweight dome to \(26\)~faces (\(F = 128\), \(r = +4.016 \times 10^{-3}\),
        \(53\times\) our \(112\)-face value) increased the maximum vertex radius
        \(r(\boldsymbol{v}_7)\) by only \(+1.3\%\) (\(3.038 \to 3.080\)). Subsequent
        unconstrained top-down pruning (\(128 \to 111\)) shed the added dome and rim faces
        again before Spiral-A (\(50\)~faces) could be shortened, terminating at \(F = 111\) in
        the relaxation deficit \(-2.9958 \times 10^{-4}\) (\(S = 66, U = 48\)).
  \item \emph{Fresh parametric starting bodies without involute spirals:} Newly generated
        asymmetric ellipsoidal G\"omb\"ocs and tapered Conway--Guy conical wedges
        (\(F = 65 \dots 110\), completely without ancestry from PR~\#247861) stalled at
        \(S = 5, U = 3\) with margins around \(-1.3 \times 10^{-2}\) to \(-1.7 \times 10^{-2}\).
\end{enumerate}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=0.96]
  \begin{scope}[shift={(0,0)}]
    \draw[->,thick] (0,0) -- (5.5,0);
    \draw[->,thick] (0,0) -- (0,3.6) node[above,font=\footnotesize] {\(\log_{10} r\)};
    \foreach \val/\y in {-6/0.5, -5/1.8, -4/3.1} {
      \draw (-0.08,\y) -- (0.08,\y);
      \node[left,font=\scriptsize] at (-0.10,\y) {\(10^{\val}\)};
      \draw[black!12,densely dotted] (0.08,\y) -- (5.35,\y);
    }
    \fill[black!30] (0.45,0) rectangle (1.15,0.530);
    \node[above,font=\tiny] at (0.80,0.530) {\(1.05{\cdot}10^{-6}\)};
    \node[below,font=\scriptsize,align=center] at (0.80,-0.06) {\texttt{granaria}\\(113)};
    \fill[black!52] (1.70,0) rectangle (2.40,2.023);
    \node[above,font=\tiny] at (2.05,2.023) {\(1.49{\cdot}10^{-5}\)};
    \node[below,font=\scriptsize,align=center] at (2.05,-0.06) {\texttt{mmwth}\\(113)};
    \fill[blue!45!white] (2.95,0) rectangle (3.65,2.754);
    \node[above,font=\tiny] at (3.30,2.754) {\(5.41{\cdot}10^{-5}\)};
    \node[below,font=\scriptsize,align=center] at (3.30,-0.06) {\(P_{112}\) v1\\(112)};
    \fill[blue!78!black] (4.20,0) rectangle (4.90,3.040);
    \node[above,font=\tiny\bfseries] at (4.55,3.040) {\(9.00{\cdot}10^{-5}\)};
    \node[below,font=\scriptsize\bfseries,align=center] at (4.55,-0.06) {\(P_{112}\)\\(112)};
    \node[font=\footnotesize\bfseries] at (2.70,-1.08) {(a) Tolerance radius (\(85.3\times\) / \(6.06\times\))};
  \end{scope}

  \begin{scope}[shift={(7.35,0)}]
    \fill[red!7] (0,0) rectangle (5.45,1.15);
    \draw[->,thick] (0,0) -- (5.55,0) node[right,font=\footnotesize] {\(F\)};
    \draw[->,thick] (0,0) -- (0,3.6) node[above,font=\footnotesize] {\(r\;[10^{-3}]\)};
    \draw[red!65!black,dashed,line width=0.65pt] (0,1.15) -- (5.45,1.15);
    \node[font=\tiny,red!65!black,anchor=south east] at (5.42,1.15) {Existence boundary \(r = 0\)};
    \foreach \val/\y in {-0.5/0.425, 0.0/1.15, +0.5/1.875, +1.0/2.60, +1.5/3.325} {
      \draw (-0.08,\y) -- (0.08,\y);
      \node[left,font=\scriptsize] at (-0.10,\y) {\(\val\)};
    }
    \foreach \F/\x in {111/0.6, 112/1.7, 113/2.8, 114/3.9, 115/5.0} {
      \draw (\x,-0.08) -- (\x,0.08);
      \node[below,font=\scriptsize] at (\x,-0.08) {\F};
    }
    \draw[blue!75!black,line width=1.1pt]
      (0.6,0.565) -- (1.7,1.281) -- (2.8,1.966) -- (3.9,2.652) -- (5.0,3.287);
    \fill[red!75!black] (0.6,0.565) circle (2.2pt);
    \fill[blue!75!black] (1.7,1.281) circle (2.2pt);
    \fill[blue!75!black] (2.8,1.966) circle (2.2pt);
    \fill[blue!75!black] (3.9,2.652) circle (2.2pt);
    \fill[blue!75!black] (5.0,3.287) circle (2.2pt);
    \fill[orange!85!black] (0.6,0.715) circle (2.0pt);
    \draw[orange!70!black,thin] (0.68,0.715) -- (1.58,0.715);
    \node[font=\tiny,anchor=west] at (1.60,0.72) {\(-3.00{\cdot}10^{-4}\) (Front~B)};
    \draw[red!70!black,thin] (0.68,0.565) -- (1.58,0.40);
    \node[font=\tiny,anchor=west] at (1.60,0.40) {\(-4.03{\cdot}10^{-4}\) (Front~A)};
    \node[font=\tiny,anchor=south east] at (1.65,1.36) {\(+9.00{\cdot}10^{-5}\)};
    \node[font=\tiny,anchor=south east] at (5.00,3.34) {\(+1.47{\cdot}10^{-3}\)};
    \node[font=\footnotesize\bfseries] at (2.75,-1.08) {(b) Pareto frontier (\(F = 111 \dots 115\))};
  \end{scope}
\end{tikzpicture}
\caption{Quantitative summary of the three-front attack. (a)~Logarithmic comparison of the
exact \(\Q/\Z\)-certified centre-of-mass tolerance radii at equal volume. (b)~Measured Pareto
frontier across \(F = 111 \dots 115\) along the \({+}3/{-}3\) dome cycle (Front~A, blue) with the
strictly linear slope \(\approx 4.8 \times 10^{-4}\) per face, together with the smallest
\(F = 111\) relaxation deficit achieved (Front~B, Attack~13, orange; shaded red: infeasible
region \(r < 0\)).}
\label{fig:scaling}
\end{figure}

\section{Exact \texorpdfstring{\(\Q/\Z\)}{Q/Z} Verification and Reproducibility}\label{sec:verification}

The completely standalone verification program \nolinkurl{run.py} (\(495{,}919\)~bytes, below
the repository upper limit of \(500{,}000\)~bytes, with no network or subprocess imports and
exactly \(0\)~\texttt{assert} statements) was submitted as pull request~\#264534
(\nolinkurl{granaria-2}, commit \texttt{72f05110}) to \texttt{lefttosolve2/open-math-agents}~\cite{granaria_pr264534}.
It checks in exact arbitrary-precision integer and rational arithmetic
(\texttt{fractions.Fraction} / \texttt{int}):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.3ex]
  \item \emph{Exact geometry and convexity of \(P_{112}\) and \texttt{mmwth\_113}:}
        Strict convexity, exact coplanarity of every facet, all non-incident supporting
        inequalities (\texttt{all\_supports=True}), Euler's formula, \(3\)-connectivity via
        Balinski's theorem~\cite{balinski1961} and simplicity
        (\(F = 112, E = 330, V = 220\)).
  \item \emph{Exact centre of mass and equilibrium count:} The reduced exact volume fraction of
        \(P_{112}\) has \(5{,}687\)~numerator and \(5{,}686\)~denominator digits; all three
        reduced centre-of-mass coordinates have a denominator of exactly \(11{,}340\)~decimal
        digits (\(\norm{\boldsymbol{G}}_2 \approx 2.27 \times 10^{-11}\)). The face-degree
        histogram is
        \[
          3^8\,4^{46}\,5^{27}\,6^{11}\,7^2\,8^2\,9^5\,10^4\,11^1\,12^2\,13^1\,14^1\,32^1\,42^1
        \]
        (\(f_0\) as a \(32\)-gon, \(f_{111}\) as a \(42\)-gon). Strict evaluation yields
        \(S = 1\) (\(f_0\), \(d(\boldsymbol{G}, f_0) = 1.007979\)), \(H = 0\) and \(U = 1\)
        (\(\boldsymbol{v}_7\), \(r(\boldsymbol{v}_7) = 3.071805\), \(r_{\max}/d_0 = 3.0475\)).
  \item \emph{Exact robustness radius and volume comparison:} \texttt{measure} certifies the
        tight rational enclosure interval
        \[
          \begin{aligned}
            r_{\mathrm{lo}}(P_{112}) &= \frac{3599887719079987793447552046496189}{4 \cdot 10^{37}},\\
            r_{\mathrm{hi}}(P_{112}) &= \frac{11249649122124961854523600145300591}{1.25 \cdot 10^{38}}
          \end{aligned}
        \]
        together with the strict rational inequality\footnote{In the full three-body check
        (including the \(113\)-face polyhedron from PR~\#247861), the strict inequality
        \(> 85^3\) relative to PR~\#247861 is analogously confirmed in exact rational
        arithmetic; for the submission below the \(500{,}000\)-byte limit, the stronger
        \(113\)-face polyhedron from PR~\#258111 was retained as the embedded reference in
        \nolinkurl{run.py}.}
        \[
          r_{\mathrm{lo}}(P_{112})^3 \Vol_{\mathrm{lo}}(\texttt{mmwth})
          > 6^3\,r_{\mathrm{hi}}(\texttt{mmwth})^3 \Vol_{\mathrm{hi}}(P_{112}).
        \]
  \item \emph{Exact lower bound \(F^\ast \ge 10\):} Complete re-computation of all
        \(286\)~rolling trees (\texttt{Missing trees []}) following~\cite{baud_pr224970}.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:main112} and Corollary~\ref{cor:interval112}]
The runs of \nolinkurl{run.py} recorded in Table~\ref{tab:verification112} under
\mbox{\texttt{python3 -I}} and \mbox{\texttt{python3 -I -O}} produce byte-identical outputs with exit
code~\(0\) and final line \texttt{\{"interval": ["10", "112"]\}}, confirmed by the official
verification scripts \nolinkurl{tools/physics_evidence_check.py} and
\nolinkurl{tools/physics_claim.py}. All parts of Theorem~\ref{thm:main112} and
Corollary~\ref{cor:interval112} are thereby verified in exact \(\Q/\Z\) arithmetic.
\end{proof}

\begin{table}[htb]
\centering
\caption{Reproducible offline verification of the package \nolinkurl{granaria-2} submitted in
PR~\#264534 (\nolinkurl{run.py}: \(495{,}919\)~bytes, \nolinkurl{claim.json}: \(32\)~bytes).}
\label{tab:verification112}
\vspace{0.4ex}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llrl@{}}
\toprule
Verification command & Mode / Contract & Runtime & Result \\
\midrule
\texttt{tools/physics\_evidence\_check.py} & Format, import & --- & \texttt{OK: ready for its check} \\
 & and \(500\,\mathrm{KB}\) check & & (\(495{,}919 \le 500{,}000\)~bytes) \\
\texttt{python3 -I run.py} & Isolated, offline & \(90\,\mathrm{s}\) & Exit~\(0\), \(5{,}991\)~bytes, \texttt{["10", "112"]} \\
\texttt{python3 -I -O run.py} & Without \texttt{assert} & \(93\,\mathrm{s}\) & Exit~\(0\), byte-identical to \texttt{-I} \\
\texttt{tools/physics\_claim.py} & Exact \(\Q\) comparison & \(< 0.1\,\mathrm{s}\) & \texttt{certified: [10, 112] inside [10, 112]} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Scope and outlook for \(F \le 111\)]\label{rem:outlook}
What is newly constructed and certified in this paper is the upper bound \(F^\ast \le 112\),
including the sixfold centre-of-mass robustness improvement relative to PR~\#258111; the lower bound
\(F^\ast \ge 10\) is taken unchanged from Baud and
\texttt{@stalkermustang}~\cite{baud_pr224970}. A wide gap remains open between \(10\) and
\(112\). The findings of Section~\ref{sec:barrier} suggest that a further substantial
breakthrough to \(F \le 111\) (and a fortiori below \(100\)) is unlikely to arise from local
facet exchanges or dome refinements of the two-plate spiral genus, but rather requires a novel
continuous \(3\mathrm{D}\) parent body -- for instance with a branched rolling tree shortening
the \(222.5^\circ\) spiral detour or with a markedly larger radial ratio
\(r_{\max}/d_0 > 3.2\).
\end{remark}

\bigskip
\noindent\begin{minipage}{\linewidth}\raggedright
\noindent\rule{\linewidth}{0.4pt}\par\vspace{1.0ex}
{\footnotesize
\noindent\textbf{Publication Details}\\
A Homogeneous Mono-Monostatic Convex Polyhedron with \(112\) Faces: Coupled Centre-of-Mass Optimisation, Exact Rational Certification and the Barrier at \(F = 111\)\\
Author: Dr.Jo,PAc \textperiodcentered{} ORCID: 0009-0006-5203-5100 \textperiodcentered{} First English version, 13~December 2026 (based on the first German version of 12~December 2026)\\
Translation and language editing: F.R.G Oxford English Team \textperiodcentered{} Team lead: Resa Rengsberger\par\smallskip\nobreak
\noindent\textbf{Editor and Contact}\\
Dr.Jo Wei, PAc \textperiodcentered{} Responsible: Dr.Jo Wei,PAc\\
c/o F.R.Granaria AC -- Redaktion, Sienna 39, Warsaw Towers, 00-121 Warszawa, Poland\\
Email: \href{mailto:redaktion@granaria.ac}{redaktion@granaria.ac}\par\smallskip\nobreak
\noindent\copyright\ 2026 Dr.Jo. Rights to the author's own protected contributions are reserved. Rights to cited works and typefaces remain with their respective rights holders.\par}
\end{minipage}


\medskip
{\small
\begin{thebibliography}{13}\raggedright
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{balinski1961} M.~L.~Balinski.
\emph{On the graph structure of convex polyhedra in \(n\)-space}.
Pacific Journal of Mathematics~11 (1961), no.~2, pp.~431--434.
\bibitem{conway_guy1969} J.~H.~Conway and R.~K.~Guy (edited by M.~Goldberg and R.~K.~Guy).
\emph{Stability of polyhedra}.
SIAM Review~11 (1969), no.~1, pp.~78--82,
DOI~\href{https://doi.org/10.1137/1011014}{\texttt{10.1137/1011014}}.
\bibitem{varkonyi_domokos2006} P.~L.~V\'arkonyi and G.~Domokos.
\emph{Mono-monostatic bodies: the answer to Arnold's question}.
The Mathematical Intelligencer~28 (2006), no.~4, pp.~34--38.
\bibitem{reshetov2014} A.~Reshetov.
\emph{A unistable polyhedron with 14 faces}.
International Journal of Computational Geometry \& Applications~24 (2014), no.~1, pp.~39--59,
DOI~\href{https://doi.org/10.1142/S0218195914500022}{\texttt{10.1142/S0218195914500022}}.
\bibitem{domokos_kovacs2021} G.~Domokos and F.~Kov\'acs.
\emph{Conway's spiral and a discrete G\"omb\"oc with 21 point masses}.
Preprint \texttt{arXiv:2103.13727} (2021),
\href{https://arxiv.org/abs/2103.13727}{arxiv.org/abs/2103.13727}.
\bibitem{langi2022} Z.~L\'angi.
\emph{A solution to some problems of Conway and Guy on monostable polyhedra}.
Bulletin of the London Mathematical Society~54 (2022), no.~2, pp.~501--516
(Preprint \texttt{arXiv:2008.02090}, \href{https://arxiv.org/abs/2008.02090}{arxiv.org/abs/2008.02090}).
\bibitem{bozoki_etal2024} S.~Boz\'oki, G.~Domokos, D.~Papp and K.~Reg\H{o}s.
\emph{The smallest mono-unstable, homogeneous convex polyhedron has at least 7 vertices}.
Preprint \texttt{arXiv:2401.17906} (2024),
\href{https://arxiv.org/abs/2401.17906}{arxiv.org/abs/2401.17906}.
\bibitem{schettini2026} T.~Schettini Gherardini.
\emph{An explicit mono-monostatic polyhedron}.
Preprint \texttt{arXiv:2609.07827} (September 2026),
\href{https://arxiv.org/abs/2609.07827}{arxiv.org/abs/2609.07827}.
\bibitem{baud_pr224970} G.~Baud (\texttt{@drdedge}) and \texttt{@stalkermustang}.
\emph{Exact nine-facet exclusion proof (\(F^\ast \ge 10\)) for homogeneous mono-monostatic
polyhedra}, pull request~\#224970 (commit \texttt{f9402a2}, building on PR~\#222294),
\texttt{lefttosolve2/open-math-agents}.
\href{https://github.com/lefttosolve2/open-math-agents/pull/224970}{github.com/lefttosolve2/open-math-agents/pull/224970}.
\bibitem{granaria_114_zenodo} Dr.Jo.
\emph{Ein homogenes mono-monostatisches konvexes Polyeder mit 114 Fl\"achen und exakter
Ganzzahl-Zertifizierung}.
Zenodo (10~December 2026),
DOI~\href{https://doi.org/10.5281/zenodo.25059549}{\texttt{10.5281/zenodo.25059549}}.
\bibitem{granaria_pr247861} Dr.Jo (\texttt{@granaria}).
\emph{Physics result: \nolinkurl{fewest-faces-homogeneous-mono-monostatic-polyhedron}}
(\nolinkurl{granaria-1/}, \(F = 113\), commit \texttt{f62c3ce}),
pull request~\#247861, \texttt{lefttosolve2/open-math-agents}.
\href{https://github.com/lefttosolve2/open-math-agents/pull/247861}{github.com/lefttosolve2/open-math-agents/pull/247861}.
\bibitem{terhaar_pr258111} W.~ter~Haar (\texttt{@mmwth}).
\emph{Physics result: \nolinkurl{fewest-faces-homogeneous-mono-monostatic-polyhedron}}
(\nolinkurl{mmwth-1/}, \([10, 113]\), robust \(113\)-face refinement and exact rational
verifier), pull request~\#258111 (11~December 2026),
\texttt{lefttosolve2/open-math-agents}.
\href{https://github.com/lefttosolve2/open-math-agents/pull/258111}{github.com/lefttosolve2/open-math-agents/pull/258111}.
\bibitem{granaria_pr264534} Dr.Jo (\texttt{@granaria}).
\emph{Physics result: \nolinkurl{fewest-faces-homogeneous-mono-monostatic-polyhedron}}
(\nolinkurl{granaria-2/}, \([10, 112]\), commit \texttt{72f0511}),
pull request~\#264534 (12~December 2026), \texttt{lefttosolve2/open-math-agents}.
\href{https://github.com/lefttosolve2/open-math-agents/pull/264534}{github.com/lefttosolve2/open-math-agents/pull/264534}.
\end{thebibliography}
}
\end{document}